\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=28mm,bottom=30mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
 pdftitle={Classical Laver tables and the Wholeness Axiom},
 pdfauthor={Boyang Hu},
 pdfsubject={Uniform arithmetic reflection and bounds on witnesses}]{hyperref}
\usepackage{bookmark}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{defn}[theorem]{Definition}
\numberwithin{equation}{section}
\newcommand{\PA}{\mathsf{PA}}
\newcommand{\ZF}{\mathsf{ZF}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\AC}{\mathsf{AC}}
\newcommand{\DC}{\mathsf{DC}}
\newcommand{\LT}{\mathrm{LT}}
\newcommand{\WA}{\mathrm{WA}}
\newcommand{\Con}{\operatorname{Con}}
\newcommand{\Prf}{\operatorname{Prf}}
\newcommand{\prov}{\operatorname{Pr}}
\newcommand{\Sat}{\operatorname{Sat}}
\newcommand{\satset}{\operatorname{Sat}_{\mathrm{set}}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\Ord}{\operatorname{Ord}}
\newcommand{\otp}{\operatorname{otp}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\num}[1]{\overline{#1}}
\newcommand{\cc}{\mathfrak c}
\newcommand{\ddc}{\mathfrak d}
\newcommand{\Cell}{\operatorname{cell}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\HH}{\mathcal H}
\newcommand{\act}{\mathcal M}
\newcommand{\fa}{\mathrel{\Rightarrow_{\mathrm{fin}}}}
\newcommand{\bd}{\mathbf 0}
\newcommand{\eps}{\varepsilon}
\newcommand{\pair}[1]{\langle #1\rangle}
\newcommand{\cp}[1]{\ulcorner #1\urcorner}
\newcommand{\dom}{\operatorname{dom}}
\newcommand{\NN}{\mathbb N}
\newcommand{\bat}{\mathrel{\triangleright}}
\newcommand{\THuge}{T_{\mathrm H}}
\newcommand{\TE}{T_E}
\newcommand{\RFN}{\operatorname{RFN}}
\newcommand{\cof}{\mathrm{cof}}
\newcommand{\Pow}{\mathcal P}
\title{Classical Laver tables and the Wholeness Axiom}
\author{Boyang Hu}
\date{December 18, 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $p_n$ be the period of the first row of the classical Laver table
of size $2^n$. We prove in Peano arithmetic that unboundedness of
the $p_n$ is equivalent to uniform arithmetic $\Sigma^0_1$ reflection
for $\ZF$ with the Wholeness Axiom $\WA_0$, with or without choice,
and likewise for $\ZFC$ with an $n$-huge cardinal for each $n$.
These theories prove the same arithmetic sentences; if consistent,
they do not prove unboundedness, which Laver derived from the
stronger axiom I3. Assuming unboundedness, every program provably
total in these theories halts on all large inputs $k$ with a
computation of code below $q(k)-1$, where $q(k)$ is the first level
with $p_n\ge 2^k$.
\end{abstract}

\section{Introduction}\label{intro}

A row of a Laver table can be computed as soon as the rows below it
are known. Yet a question about the first row leads to elementary
embeddings of the universe. To state the question, write the elements
of the table $A_n$ in the order $1,\ldots,2^n$, denoting the last
element by $0$. Addition of indices is cyclic. The defining laws are
\[
 a*1=a+1,\qquad a*(b*c)=(a*b)*(a*c).
\]
For instance, the first row of $A_2$ reads $2,0,2,0$. The first
return to zero occurs in column $2$, and the rest of the row repeats
this block. In every $A_n$ the first return gives the least positive
period $p_n$ of the cyclic first row. The period stays the same or
doubles when we go up one level. We study the assertion
\begin{equation}\label{main}
 \LT\quad\equiv\quad \forall k\in\NN\ \exists n\ge1\ (p_n\ge 2^k).
\end{equation}
Whenever the minimum exists we write
$q(k)=\min\{n\ge1:p_n\ge 2^k\}$.

Laver obtained finite left-distributive algebras from elementary
embeddings of a rank into itself \cite{laver}. Dougherty and Jech
\cite{dj} related freeness in the inverse limit to an algebra of
increasing functions on the natural numbers. Their work explains
both the role of critical points and how to obtain finite conclusions
from large cardinal hypotheses of finite order. The estimates of
Dougherty \cite{dougherty1,dougherty2} show how rapidly the number
of critical points can grow between two points of an orbit. We will
need a version of this phenomenon that preserves a prescribed finite
configuration. In the converse direction we draw on the use of
columns and rejection tests in the work on finite-order arithmetic
and Zermelo set theory in \cite{atlas}. The additional problem here
is to represent the graph of an elementary map on a whole rank,
including arguments that become available only after a code for the
graph has been chosen.

The set theory we use has a unary function symbol $j$. It expresses
a nontrivial elementary embedding of the universe into itself.
The scope of the schemes matters. Following the distinctions in
\cite{corazza,hamkins,jeon}, we use bounded separation in the language
with $j$, and restrict both replacement and the elementarity scheme
to the pure language of membership. Write $W^-=\ZF+\WA_0$ for this
theory and $W^+=\ZFC+\WA_0$ for its extension by choice. We will
compare them with $\THuge$, which adds to $\ZFC$ one axiom for
each $n\ge1$ asserting the existence of an $n$-huge cardinal.
The critical point may vary with the axiom. Taranovsky
\cite[Theorem 6.4 and the following note]{taranovsky} gave a
conservativity comparison on the choice side using a cut in a
nonstandard model. Jeon \cite[Question 7.3]{jeon} asked about
equiconsistency with and without choice. We give proof transformations
verified in arithmetic, including a transfer from choice to the
choiceless theory. Even in the presence of
choice it makes a difference whether the quantifier over $n$ belongs
to the metatheory or to set theory itself.

\begin{mainthm}\label{main:a}
For $S,T$ among $W^-,W^+,\THuge$, Peano arithmetic proves that
$S$ and $T$ have the same provability predicate on all codes of
arithmetic sentences and that $\Con(S)\leftrightarrow\Con(T)$.
It also proves
\[
 \LT\ \longleftrightarrow\ \RFN^{\rm arith}_{\Sigma^0_1}(S)
 \ \longleftrightarrow\ \RFN^{\rm arith}_{\Pi^0_2}(S)
 \ \longleftrightarrow\ \Con(S+\Gamma),
\]
where $\Gamma$ consists of the arithmetic $\Pi^0_1$ sentences true
in the background arithmetic, interpreted in set theory.
\end{mainthm}

Here uniform reflection says that a proof of a numeral instance
guarantees its truth, with a single quantifier over formula codes.
The distinction between the two consistency assertions is essential.
If $\PA+\Con(S)$ is consistent, it does not prove $\LT$.
The full comparison in Theorem~\ref{comparison:all} includes four
further presentations of the theory.

\begin{mainthm}\label{main:b}
Work in $\PA+\LT$. Let $S$ be one of the theories in Theorem~\ref{main:a}. Suppose $S$ proves
$\forall x\,\exists\vec y\,\theta(\vec a,x,\vec y)$ in its arithmetic
interpretation, where $\theta$ is bounded and the parameters are
given by numerals. For every sufficiently large $k$, each $x\le k$
has witnesses with every component strictly below $q(k)-1$.
One may add $\neg\LT$, the premises $\Gamma$, or both to $S$.
In particular, a deterministic program $g$ with a proof of totality
has, on input $k$ itself, a complete successful computation of code
$c$ satisfying
\[
                    g(k)<c<q(k)-1<q(k)
\]
for all sufficiently large $k$.
\end{mainthm}

The threshold may depend on the entire syntactic input, including
the proof. All these data can be quantified over inside arithmetic.
The assertion about eventual domination in the standard natural
numbers is conditional on the truth of \eqref{main}.

\subsection{How the two directions fit together}

Our intermediate theory $\TE$ describes embeddings between two
possibly different ranks, with a prescribed finite part of the
critical orbit still in the domain. From such an embedding we retain
only membership information visible below a chosen height. In a
product of two such traces one can lower the target height of the
left factor. Consequently the left-associated powers reach an
identity after finitely many steps. They form exactly a classical
table. The length of the original critical orbit now gives a lower
bound for a period.

For the reverse implication, fix a proof in $\TE$. We first ask how
long a finite configuration of rows would have to be to supply
witnesses for its conclusion. We call such a configuration a
\emph{trial}. In a trial at level $s$ numbers appear successively,
always with values below $s$. If there were arbitrarily long trials
missing the required witnesses, we could keep a name for the offending
input and decide successively more formulas about it. Every finite
part of the resulting diagram would still occur in a failing trial.
The diagram supports an interpretation of set theory in which the
proof is sound. A bounded arithmetic fact about the named input
could then be read back in a failing trial, a contradiction.

Two features make this argument possible. First, a label chosen
today must answer queries with arguments introduced later. We store
two bits of information about its admissibility, and read its relation
by comparing two short prefixes of an earlier edge with the new
arguments. Second, the diagram need not give an externally well-founded
model. We interpret sets by a definable quotient inside successive
segments of the diagram. The next segment bounds the range required
by replacement in the preceding one. We only have to code the graph
of the embedding on a specified segment.

The length argument in Sections~\ref{sec:trial}--\ref{sec:quotient}
and the finite table arguments in Sections~\ref{sec:scale} and
\ref{sec:square} use $\PA$ alone. Section~\ref{sec:size} invokes
$\LT$ to choose the level and build the trial. Inserting low bits gives an exact change
of scale in a finite table. We then double a list of entire rows,
keeping their action on a base column fixed. This gives enough room
for all inputs up to $k$ before the first level at which the period
reaches $2^k$. The last part of the paper compares theories, including
a local forcing argument for choice, and carries the bounds through
the proof transformations.
\tableofcontents
\section{Theories and arithmetic conventions}\label{sec:statement}

\subsection{Two uses of elementarity}

Our formulation of $\ZF$ has extensionality, empty set, pairing, union,
power set, infinity, foundation, separation and functional replacement.
Both schemes allow parameters. We take choice to say that every set
can be well ordered. In $W^-$ and $W^+$ we add $\exists x\,(jx\ne x)$
and the universal closures
\[
                 \phi(\vec x)\ \longleftrightarrow\ \phi(j\vec x)
\]
for every pure formula, that is, every formula of the language of
membership. In addition we allow separation with parameters for
bounded formulas of the expanded language. In such a formula a bound
may be a term containing iterates of $j$ and must omit the variable
being bound. There is no replacement scheme for formulas involving
$j$. In particular, producing each of a sequence of finite proofs
in this theory requires less than collecting the corresponding
iterations of $j$ inside the theory.

In the pure language let $E(m,\kappa)$ assert that there are limit
ordinals $\omega<\lambda<\mu$ and an elementary embedding
$e:V_\lambda\longrightarrow V_\mu$ whose least moved ordinal is
$\kappa$, with a sequence
\begin{equation}\label{orbit}
 u_0=\kappa,\qquad u_{i+1}=e(u_i)\quad(i<m),\qquad
 u_i<\lambda\quad(0\le i\le m).
\end{equation}
This time elementarity is a single assertion about a set function.
It uses satisfaction for set structures and ranges over all formula
codes with assignments of the appropriate lengths. Put
\[
 E(m)=\exists\kappa\,E(m,\kappa),\qquad
 \TE=\ZF+\{E(\num m):m\in\NN\},\qquad \TE^+=\TE+\AC .
\]
There is a separate axiom at each order. In a pure formula, a numeral
is specified by a formula defining the indicated finite ordinal.
Start with the empty set and at each step bind the previous value $w$
by a fresh variable and define its successor $v$ by
$\forall z\,(z\in v\leftrightarrow z\in w\lor z=w)$.
This convention makes the order recoverable from an axiom instance.

\subsection{Working with proofs in arithmetic}

We describe our conventions in some detail because later a proof,
its conclusion, and the number of witnesses asked for may all have
nonstandard codes. Write $\pair{x,y}=2^x(2y+1)$ for the code of a
list with head $x$ and tail of code $y$. The empty list has code zero. In set-theoretic arguments the same
brackets denote the Kuratowski ordered pair or, with an index range,
an indexed family.
Both fields of a nonempty list are strictly smaller than its code.
Trees have a constructor number and a list of immediate constituents.
Variables are numbered. We fix an order on the free variables and
allow assignments padded through the largest index. An unused entry
can be filled with zero in arithmetic or with any element in a
nonempty domain. Renaming, substitution avoiding capture, dualization
and relativization are recursions on finite trees.

We write $\widehat a$ for the translation of an arithmetic formula
into set theory. For longer arguments we also write $\iota(a)=\widehat a$.
Its quantifiers range over $\omega$. Terms are
evaluated by binding their values from the innermost operations
outwards, using finite recursion graphs for successor, addition,
multiplication and exponentiation. Pure $\ZF$ proves existence and
uniqueness of these values. Pure separation on $\omega$ proves each
translated induction axiom. These proofs can be generated from the
given terms and formulas. Thus $\PA$ verifies the translation of
arithmetic proofs line by line.

Use a classical Hilbert calculus with propositional axioms
\[
\begin{gathered}
 A\to(B\to A),\qquad (\neg B\to\neg A)\to(A\to B),\\
 (A\to(B\to C))\to((A\to B)\to(A\to C)).
\end{gathered}
\]
Use universal instantiation by a term free for the variable and
$\forall v(A\to B)\to(A\to\forall v B)$ when $v$ is not free in $A$.
Include reflexivity, substitution for equality and the closed
nonlogical axioms. The rules are modus ponens and generalization.
A proof line carries either its axiom template and generating data
or the indices of earlier lines used by its rule. Write $\Prf_T(d,b)$
for the check of this information with last line $b$, and
$\prov_T(b)$ for $\exists d\,\Prf_T(d,b)$. We use
$\neg\forall v\,(v=v)$ as the contradiction in $\Con(T)$.
For the recursive theories used here the checks are primitive
recursive. If necessary their computations can be supplied as
additional finite records.

We frequently collect finitely many witnesses in $\PA$ without
requiring a decision procedure for the relation they satisfy.
Induct on the length of the initial segment already collected.
At the successor step append one witness. The same argument works
if the next choice depends on the preceding list and the relation
guarantees a continuation for every legal prefix. Thus we may take
maxima of finitely many bounds, choose least representatives and
concatenate internally finite lists of proofs.

\subsection{Partial truth}

For a bounded formula, compute terms first and record the evaluations
of each subformula at every value below the relevant bound.
Induction on the syntax tree, with induction on interval length at a
bounded quantifier, proves existence and uniqueness of the answer in
$\PA$. Denote this predicate by $\Tr_{\rm bd}$. For $\Sigma^0_1$
and $\Pi^0_2$ use, respectively, an existential block and a universal
block followed by an existential block in front of a bounded matrix.
Empty blocks are allowed. Quantifying over lists of the indicated
lengths gives $\Tr_\Delta$ for either class $\Delta$. We use the
single arithmetic sentence
\begin{equation}\label{reflection:def}
\begin{split}
 \RFN^{\rm arith}_\Delta(T)\ \equiv\ \forall b,\vec a,d\ \bigl(&
 \operatorname{Form}_\Delta(b,|\vec a|)\ \land\
 \Prf_T(d,\cp{\iota(b(\num{\vec a}))})\\
 &\longrightarrow\Tr_\Delta(b,\vec a)\bigr).
\end{split}
\end{equation}
Here the first predicate checks the syntax and the assignment length.
Corner quotes with variable inputs stand for code construction.
The quantifiers in \eqref{reflection:def} are internal. The proof
that the partial truth predicate agrees with any one of its instances
is generated recursively from the instance. This is quite different
from using a truth predicate for arbitrary arithmetic formulas.

Let $\sigma(k)$ denote the existential assertion about $n$ in
\eqref{main}. Include the table as part of the witness, writing its
entries in base $2^n+1$. The defining laws can be checked by bounded
loops, and each positive candidate period smaller than $2^k$ can be
excluded by a mismatch in one cycle. These are bounded tests in the
language with exponentiation. In particular $\sigma$ has the required
$\Sigma^0_1$ presentation.
\section{Cyclic powers and the action of a row}\label{sec:tables}

For an element $g$ of a left-distributive system let $g^{[1]}=g$ and
$g^{[i+1]}=g^{[i]}*g$. We will use the same finite calculation both
to construct tables and to recognize them inside an algebra of traces.
For background on the monogenic case see \cite{drapal}.

\begin{lemma}\label{table}
Suppose $I*x=x$ and $x*I=I$. If the first occurrence of $I$ among
the powers of $g$ is $g^{[t]}$, then $t=2^s$ and these $t$ powers,
in order, form $A_s$. Conversely there is exactly one $A_s$ for
every $s\ge0$. In each row the first positive column giving zero is
its period, which divides the table size. Reduction modulo a smaller
table size is a homomorphism. In one lift a period stays fixed or
doubles.
\end{lemma}

\begin{proof}
Write $x_i=g^{[i]}$. There can be no repetition before $x_t$, since
right multiplication by $g$ would then give an earlier occurrence of
$I$. After $x_t$ the sequence starts again. Left distributivity gives
\begin{equation}\label{tbl:row}
                    a*(b+1)=(a*b)*(a+1)
\end{equation}
in index notation. Indeed $x_i*x_1=x_{i+1}$, and if $x_i*x_j=x_c$
then $x_i*x_{j+1}=x_c*x_{i+1}$. Descending induction on $i<t$
now constructs its whole row. The first value has index $i+1$.
Each later step uses a row with larger index, so the indices increase
strictly until $t$ is reached. The identity row restarts the block.
Since $x_i*x_t=I$, its length $d_i$ divides $t$ and is at most $t-i$.

The same recursion is forced in a table of prescribed size. The zero
row starts at $1$ and is the identity by \eqref{tbl:row}. In a
nonzero row the last entry must be zero, since otherwise the next
entry would be strictly larger than the first. Thus the recursion
also proves uniqueness.

We check that $t$ is a power of two by induction on $t$, the case
$t=1$ being immediate. Left translation is a homomorphism, so the
$i$th row is the sequence of powers of $x_{i+1}$. For $i<t$ its
first hit on $I$ occurs earlier than $t$. Hence every $d_i$ is a
power of two. Let $B$ be the largest power of two dividing $t$.
If $B<t$, the odd quotient is at least three. Put $a=t-2B>0$.
For $a<c<t$ we have $d_c\mid B\mid a$, whence
$x_c*x_{a+1}=x_{c+1}$. The row of $x_a$ therefore runs through
$x_{a+1},\ldots,x_t$ without skipping an index. This gives
$d_a=2B$, impossible.

For existence start with the one-element table and suppose a table
of size $d$ has been constructed. At size $2d$ set the zero row
equal to the identity and construct the other rows in descending
order, starting in column zero with value zero and using
\eqref{tbl:row}. Throughout a row, reduction modulo $d$ agrees with
the old recursion, by induction on the rows and then on the columns.
If the old period is $p$, the new entry in column $p$ is zero or $d$.
In the second case there is no return before $2p$, since a return
must project to zero. Strict increase forces the entry at $2p$ to
be zero. Both possible periods divide $2d$, so the cyclic convention
is respected.

It remains to check distributivity. Cases with a zero variable follow
from the zero row and column. Descend first on $a$, then on $b$, and
ascend on $c$, starting at zero. We obtain
\[
\begin{aligned}
 a*(b*(c+1))
  &=(a*(b*c))*(a*(b+1))\\
  &=((a*b)*(a*c))*((a*b)*(a+1))\\
  &=(a*b)*(a*(c+1)).
\end{aligned}
\]
The first line expands $b*(c+1)$ and uses that $b*c$ is zero or
larger than $b$. The second uses the induction hypothesis at $c$
and the row recursion. The last uses the already treated row $a*b$
and the recursion once more.
\end{proof}

\subsection{Two operations on rows}

At level $s$ let $v_s$ be the two-adic valuation truncated at $s$,
with $v_s(0)=s$. A row with index $a$ acts on $\{0,\ldots,s\}$ by
\[
                       J_a(t)=v_s(a*2^t).
\]
At level $h\le s$ the output is zero exactly when that row's period
divides the input. As the period is a power of two, this proves
$v_s(a*y)=J_a(v_s(y))$. In particular $J_a(t)\ge t$. If
$J_a(t)=h<s$, the period at level $h+1$ divides $2^{t+1}$ by
Lemma~\ref{table}, so $J_a(t+1)>h$. We call the value $s$
\emph{saturation}. Until saturation the action is strictly increasing.

Write $\Fix(J,u)$ if $J$ fixes every $t<u$. The critical point
$c_{J_a}$ is $v_s(a)$, with $s$ used for the identity. In fact the
projection at level $v_s(a)$ is the identity row. If this level is
below $s$, one level higher the row is nonzero and its period is at
most half the size of the table. This proves the assertion and shows
that $\Fix(J,u)$ is equivalent to $c_J\ge u$.

We keep the row index even when working with its action. Define
\[
 J_a\bat J_b=J_{a*b},\qquad J_aJ_b=J_{a*(b+1)-1}.
\]
Juxtaposition means composition, with the right factor applied first.
Indeed, on table elements the composite of two left translations is a
homomorphism taking $1$ to $a*(b+1)$. The indicated left translation
has the same value there, and $1$ generates the table. Distinct left
translations have distinct values at $1$. This proves associativity
at the level of row indices and identifies the zero row as the unit.
The identities we use are
\begin{align}
 (J\bat K)J&=JK,& c_{J\bat K}&=Jc_K,\label{acteq}\\
 \Fix(K,u)&\ \Longrightarrow\ \Fix(J\bat K,Ju),\label{fixeq}\\
 (JK)\bat P&=J\bat(K\bat P)=(J\bat K)\bat(J\bat P).\label{rowid}
\end{align}
The first equation is distributivity on table elements. The critical
point equation is the valuation calculation above, and implies
\eqref{fixeq}. Applying the two descriptions of a composite to the
index of $P$ gives \eqref{rowid}. Thus applying $J$ to an entire
configuration replaces a row $K$ acting in it by $J\bat K$.

All finite assertions here are provable in $\PA$. In $\PA+\LT$
the first level with $1*2^t\ne0$ is $q(t+1)$. Its valuation there is
$q(t+1)-1$, and every higher projection preserves that valuation.
Consequently
\begin{equation}\label{jstar}
 j_*(t)=q(t+1)-1,\qquad J_1(t)=\min\{s,j_*(t)\}.
\end{equation}
By taking a level above the values being compared we see that $j_*$
is strictly increasing. In particular $j_*(0)=1$ by $A_1,A_2$.
\section{Reading a period from a critical orbit}\label{sec:upper}

The first use of the embedding scheme takes place entirely in pure
set theory. We will later need the last image point of the orbit,
even though it need not be in the domain of the embedding.

\begin{lemma}\label{upper:layers}
In $\ZF$, let $e$ witness $E(m,\kappa)$ and put
$u_{m+1}=e(u_m)$. The ordinals $u_0,\ldots,u_{m+1}$ are strictly
increasing limits above $\omega$. For each of them, say $\delta$,
and each $a<\delta$, there is no cofinal map $V_a\to\delta$.
Each $V_\delta$ satisfies $\ZF$. Both inclusion and the restriction
of $e$ are elementary between successive ranks on this list.
\end{lemma}
\begin{proof}
Inside a rank of limit height the cumulative hierarchy up to any
lower height is computed correctly. The sequence defining it has
only a fixed finite overhead in rank. The same observation applies
to satisfaction for a lower rank. Use functions with finite ordinal
domain for assignments. Tuples from $V_a$, sets of such tuples and
a table assigning a set of tuples to each subformula have rank below
$a+\omega$ for $a>\omega$. Complements, intersections and projections
give the same table inside and outside the limit rank. This checks
each code, without requiring a truth predicate for the ambient
universe. In particular $e(V_a)=V_{e(a)}$, and relativization gives
elementarity of the restriction to $V_a$.

The map fixes $\omega$ and each of its elements, preserves order and
successor, and never decreases an ordinal. Thus its critical point
$u_0$ is a limit above $\omega$. It fixes $V_{u_0}$ pointwise by
rank induction. Indeed, once a rank is preserved and each of its
points is fixed, membership in any subset of it is preserved point
by point. Consequently $V_{u_0}\prec V_{u_1}$. A cofinal map
$V_a\to u_0$ as in the statement would be in the domain of $e$.
Its image would have the same domain and the same individual values
but would have to be cofinal in $u_1$.

The assertion excluding such maps is absolute at higher limit ranks,
since any counterexample has only finite extra rank. This assertion,
the limit property and the elementary inclusion transfer successively
by $e$. For the last inclusion the two source parameters are
$u_{m-1},u_m$ if $m>0$. The case $m=0$ was proved directly.
Strict increase follows by applying $e$ to successive inequalities.

The elementary set existence axioms hold by the limit height, and
separation follows by taking a subset in the surrounding universe,
using satisfaction for $V_\delta$. For replacement collect the
unique values in the surrounding universe by that same satisfaction
relation. Their ranks must be bounded below $\delta$. Otherwise
extend the function assigning ranks to a suitable $V_a$ by zero
off its original domain and obtain a forbidden cofinal map. Hence
the collection belongs to $V_\delta$. The argument works uniformly
for the codes of all scheme instances.
\end{proof}

\begin{prop}\label{upper:zf}
There is a single proof
\begin{equation}\label{upper:uniform}
 \ZF\vdash\forall k\in\omega\,
             (E(k+1)\longrightarrow\widehat{\sigma}(k)).
\end{equation}
\end{prop}
\begin{proof}
Fix the indicated witness and put $\gamma=u_{k+1}$,
$\eta=u_{k+2}$, $D=V_\gamma\prec V_\eta$. We use elementary maps
$F:V_\xi\to V_\theta$ between limit ranks with
$\omega<\xi\le\theta$. Allow elementary inclusions, with
$c(F)=\xi$. Otherwise require that the orbit starting at the least
moved ordinal $c(F)$ reaches or passes $\xi$ in finitely many
steps. This condition persists on restricting to a lower limit
rank $V_\delta$ with target $V_{F(\delta)}$. Either the restriction
is the identity on its domain, or the original orbit can be stopped
at its first crossing of $\delta$.

\emph{Traces.}
Take $\xi=\gamma$ and $\theta\le\eta$. The map
$J=e\upharpoonright D$ qualifies. Retain from each map the relation
\[
 T_F=\{(x,y)\in D^2:y\in F(x)\}.
\]
The first ordinal $\alpha$ on its diagonal is $c(F)$, with the
default value $\gamma$ for an empty diagonal. For $R\subseteq D^2$
write $R_\alpha=R\cap V_\alpha^2$. Define
\begin{equation}\label{traceprod}
          (T_F*R)_\alpha=F(R_\alpha)\cap V_\alpha^2
                   \qquad(\alpha<\gamma).
\end{equation}
These sections agree on overlaps, since $F(V_\alpha)$ contains
$V_\alpha$. Each membership test on the right uses just the trace
at the argument $R_\alpha\in D$. The product therefore depends only
on $T_F$, and the inclusion trace $I$ acts as a left identity.

\emph{Lowering the target.}
Suppose $T_F\ne I$. The last point before the orbit crosses
$\gamma$ has image at least $\gamma$. We can take arbitrarily large
limit $\delta<\gamma$ above that point, since the preceding lemma
implies uncountable regularity. Thus $F(\delta)>\gamma$.
For any second trace $T_G$, the restriction of $G$ to $V_\delta$
belongs to $V_\eta$, since $G(\delta)<\eta$. There it witnesses
the existence of an allowed map with source $V_\delta$ and trace
$(T_G)_\delta$. The assertion includes the finite crossing condition
or the inclusion alternative. Both parameters belong to $D$. By
$D\prec V_\eta$ there is such a map
$g:V_\delta\to V_\varepsilon$ with $\varepsilon<\gamma$.

Apply $F$ to this small map and then restrict it to $D$.
\[
 K=F(g):V_{F(\delta)}\longrightarrow V_{F(\varepsilon)},\qquad
 H=K\upharpoonright D:D\longrightarrow V_{K(\gamma)} .
\]
Here $K(\gamma)<F(\varepsilon)<\theta$. The trace equation for $g$
transfers to $K$ and gives
$T_H=F((T_G)_\delta)\cap D^2=T_F*T_G$. For the last equality restrict
to each $V_\alpha^2$ with $\alpha<\delta$ and use compatibility.
In fact for $\delta\le\alpha<\gamma$ the restriction of
$F((T_G)_\alpha)$ to $V_{F(\delta)}^2$ is $F((T_G)_\delta)$.
This proves closure and the strict decrease of the least possible
target height for a nonidentity left factor.

The small trace also determines $c(g)=\min(c(G),\delta)$.
If $T_G=I$, the restriction of $K$ fixes $D$ pointwise. Hence
$T_F*I=I$. Otherwise take $\delta>c(G)$ to get
\[
                      c(H)=\min\{F(c(G)),\gamma\}.
\]

\emph{Distributivity.}
Given $\alpha<\gamma$ take $\delta$ large enough that
$B=R_\alpha\in V_\delta$ and $\alpha<\delta$. The values $g(B)$
and $G(B)$ agree on $V_\alpha^2$ by equality of the restricted
traces. Using $K(F(B))=F(g(B))$ we get
\[
\begin{aligned}
 (T_F*(T_G*R))_\alpha
   &=F(g(B)\cap V_\alpha^2)\cap V_\alpha^2\\
   &=K(F(B))\cap V_\alpha^2\\
   &=(T_H*(T_F*R))_\alpha .
\end{aligned}
\]
In the last step one can intersect $F(B)$ with $V_\alpha^2$
before applying $K$, since $K(V_\alpha)\supseteq V_\alpha$.
The identity left factor gives the law directly.

\emph{The period.}
The left-associated powers of $T_J$ must reach $I$. Otherwise their
least target heights would descend indefinitely. Lemma~\ref{table}
identifies the powers with $A_n$ for some $n\ge1$, with $T_J$
at index $1$. Now start at $T_J$ and multiply on the \emph{left}
by $T_J$ a further $k$ times. The critical points are
$u_0,\ldots,u_k<\gamma$, so all the corresponding indices are
nonzero. Their valuations start at zero and increase strictly under
$J_1$. If $k>0$, the last input is divisible by $2^{k-1}$.
Since the output is nonzero, the power of two $p_n$ cannot divide
$2^{k-1}$, proving $p_n\ge2^k$. For $k=0$ only positivity is needed.
\end{proof}

\begin{lemma}\label{upper:translate}
$\PA$ verifies a transformation of $\TE$ proofs into $W^-$ proofs
preserving their pure conclusions.
\end{lemma}
\begin{proof}
In $W^-$ use bounded separation on $X\times j(X)$ to obtain
$j\upharpoonright X$. The two component variables can be bounded by
$X$ and $j(X)$. If a set of rank $a$ is moved, some ordinal in
$a+1$ is moved. Otherwise pure induction on rank with the set
parameter $j\upharpoonright V_{a+1}$ proves that the given set is
fixed. Bounded separation now yields a least moved ordinal $\kappa$.
Use $j\upharpoonright\omega$ and pure induction to see that every
natural number is fixed. Hence $\kappa>\omega$ is a limit and
$j(\kappa)>\kappa$. Apply pure elementarity to the single formula
for set satisfaction. Codes and the indices of assignments are fixed,
so $j\upharpoonright V_\lambda$ is elementary for all codes at once.

Given the input $m$, write down terms $\kappa_i=j^i(\kappa)$ up to
$i=m+2$. Instantiate preservation of order and of limit ordinals
at each step. Use $\lambda=\kappa_{m+1}$ and $\mu=\kappa_{m+2}$.
Starting with the empty graph append the pairs
$\pair{i,\kappa_i}$ through $i=m$. Each extension uses a fixed
derivation verifying the new domain, preservation of the earlier
values and the new recursion equation. This gives a proof of
$E(\num m)$. Replacing each scheme line by this proof and adjusting
earlier line references is primitive recursive. Induction on the
number of steps and then on proof length verifies it in $\PA$.
The induction producing the sequence of proofs takes place in
arithmetic. No set of iterates of arbitrary length has been collected
in $W^-$.
\end{proof}

\begin{prop}\label{prop:upper}
$\PA$ proves both implications
\[
\begin{aligned}
 \RFN^{\rm arith}_{\Sigma^0_1}(W^-)
       &\longrightarrow \RFN^{\rm arith}_{\Sigma^0_1}(\TE),\\
 \RFN^{\rm arith}_{\Sigma^0_1}(\TE)&\longrightarrow\LT .
\end{aligned}
\]
\end{prop}
\begin{proof}
Use Lemma~\ref{upper:translate} for the first implication. For the
second, instantiate the fixed proof of \eqref{upper:uniform} at the
numeral for $k$, verify its successor and append the scheme axiom
$E(\overline{k+1})$. This constructs a $\TE$ proof of the translation
of $\sigma(\num k)$. Apply reflection and the evaluation equations
for this fixed formula.
\end{proof}
\section{Finite trials}\label{sec:trial}

We turn to the converse. In the next several sections all reasoning
takes place in $\PA$. We do not assume that the periods are unbounded.
A trial consists of a chain of increasing tuples of positions in a
table, together with a single row acting as a shift along the chain.
The level $s$ of the table bounds the numerical values that can
appear in the trial. Its length measures how many times we can move
to a later tuple while keeping information already obtained.

\begin{theorem}[Finite witnesses]\label{finite:witness}
$\PA$ proves the following assertion, uniformly in a bounded arithmetic
matrix $\theta$, a parameter list $\vec a$ and a proof code. If the
proof is a $\TE$ proof of
$\iota(\forall x\,\exists\vec y\,\theta(\num{\vec a},x,\vec y))$,
there is an $\ell\ge1$ such that every trial of length $\ell$ at any
level $s$ satisfies
\[
           \exists\vec y<s\quad\Tr_{\rm bd}(\theta,\vec a,x,\vec y)
\]
for every input $x$ it admits. The bound is componentwise and the
witness list may be empty.
\end{theorem}

The assertion makes sense even if some lengths admit no trials.
Only in Section~\ref{sec:size} will we prove existence at the levels
needed for Theorem~\ref{main:b}.

\subsection{Columns and edges}

Fix a table $A_s$. A column of height $H$ is a strictly increasing
tuple $S=(S_0,\ldots,S_H)$ from $[0,s)$. Our base column $B$ is
the first $H+1$ points of the orbit of the critical point of a
nonidentity row, with $H\ge6$ and $B_H<s$. An edge $S\to T$
requires $S_H<T_0$ and, for each $1\le r\le H$, a row $Q$ such that
\begin{equation}\label{edge}
 \Fix(Q,S_0),\qquad QS_i=T_i\ (0\le i<r),\qquad QT_{r-1}\le T_r .
\end{equation}
Different positions may use different rows. The last inequality
leaves room for one more application of the witness. At position
one, for example, $Q$ takes the starting point to $T_0$ and takes
$T_0$ no farther than $T_1$.

There are two ways of producing new edges. If $JT_H<s$, applying
$J$ gives $JS\to JT$ with witnesses $J\bat Q$ by
\eqref{acteq}--\eqref{fixeq}. Also, if $T\to V$, with witness $D$
at position $r$, then $D$ fixes $S$ pointwise. The row $D\bat Q$
maps the first $r$ entries of $S$ as required and fixes everything
below $S_0$. For the final inequality use
\[
 (D\bat Q)V_{r-1}=DQT_{r-1}\le DT_r<DV_{r-1}\le V_r .
\]
The strict inequality follows from $T_r<V_{r-1}$ and the last
bound. Thus edges compose.

Call $T$ available if $B\to T$. Between available columns all
witnesses belong to
\[
                \act=\{J:\Fix(J,B_H+1)\}.
\]
This set contains the identity and is closed under both operations
on rows. Its members preserve $B$. In what follows all actions
are by members of $\act$ unless we are constructing a trial or
starting from $B$. Applying a row to a prefix requires only that the
last position of that prefix have image strictly below $s$.

\subsection{Cells and the range of numbers}

Call $t=T_0$ the time of $T$. At time $t$ we have a bottom cell
$\bd$ and positive cells
\[
 c=(p_c,A^c),\qquad B_H<p_c<a_c=A^c_0<\cdots<A^c_5<t .
\]
Put $\bd<c$ for every positive $c$, and for positive cells put
$b<c$ if $A^b_5<p_c$. Write $\le$ for this strict order together
with equality. The order need not compare all pairs. Rows act on
the coordinates and fix the bottom cell. The bottom cell is always
eligible. For a positive cell its eligibility at a column is the test
\begin{equation}\label{elig}
 E_c(T)\ \equiv\ \exists Q\in\act\
 \bigl(\Fix(Q,a_c)\land\bigwedge_{i=0}^5 QA^c_i=T_i
                         \land QT_5\le T_6\bigr).
\end{equation}
Acting by $J$ carries this test to the image test with witness
$J\bat Q$. The two cutoffs $p_c<a_c$ serve different purposes.
A row fixing everything below $a_c$ can move $a_c$ while leaving
unchanged the range of cells below $c$.

After two edges any two cells present at the beginning have a common
strict upper cell that is eligible. Indeed, if $O\to U\to T$, take
$p=O_0$ and $A=U_{\le5}$. The sixth witness of $U\to T$ verifies
\eqref{elig}, and all the original cell coordinates lie below $p$.

Write $T^-$ for $T$ with its last entry deleted. Let $e(n)$ be the
least possible last coordinate of the endpoint of a chain of $n$
edges of height $H-1$ starting at $B^-$. Allow all rows here. Set
$e(n)=s$ when there is no such chain. A number $n$ is present at
time $t$ if $e(n)<t$. Cutting off the last edge shows that the
numbers present form an initial segment and that $n\le e(n)$ when
$e(n)<s$. In particular the test is finite, since $n\ge s$ can be
discarded. Zero is present at every available column. Row actions
on numbers preserve their values.

\begin{lemma}\label{short:edge}
If $T$ is available and $e(n)<T_0$, there is a chain
\[
 T^-=Z^0\to\cdots\to Z^n,\qquad Z^n_{H-1}<T_H .
\]
Its witnesses belong to $\act$, and $e(n+1)<T_H$.
\end{lemma}
\begin{proof}
Apply the position $H$ witness $Q$ of $B\to T$ to a chain realizing
$e(n)$. The first column becomes $T^-$ and the last coordinate is
$Qe(n)<QT_0\le QT_{H-1}\le T_H$. The transported witnesses fix
everything below $T_0$ and in particular belong to $\act$.
Prepend the truncated edge $B^-\to T^-$ to obtain the last assertion.
\end{proof}

\begin{defn}\label{trial}
A trial of length $\ell\ge1$ consists of the data $s,H,B$ above
with $H\ge\ell$, a chain $T^0\to\cdots\to T^\ell$ of available
columns, a row $P\in\act$ and two positive cells $\cc,\ddc$ eligible
at $T^0$, such that
\[
 PT^i=T^{i+1}\quad(0\le i<\ell),\qquad
 \Fix(P,p_{\cc}),\qquad P\cc=\ddc>\cc .
\]
It admits $x$ if $e(x)<T^0_0$. We call a chain with the indicated
action of $P$ synchronized.
\end{defn}

\subsection{Tests on prefixes}

We need to retain some parameters unchanged as time advances and
move others by rows. A parameter $X$ at time $t$ has a value
$X_{v,J}$ at each slot $(v,J)$ with $Jt\le v<s$.
Write $JX=X_{Jt,J}$ and $X|_v=X_{v,\id}$. We call the latter
operation extension. Whenever the expressions are defined we require
\begin{equation}\label{slots}
 X_{t,\id}=X,\qquad (X_{v,J})_{w,K}=X_{w,KJ},\qquad
 \Fix(J,t)\ \Longrightarrow\ X_{v,J}=X|_v .
\end{equation}
Cells and numbers have these properties. The next section constructs
a third sort of parameter, called a label. We generally suppress
extension to the time at which an expression is evaluated.

A test of rank $r$ uses parameters at $T_0$ and just the prefix
$T_{\le r}$. For this definition any strictly increasing prefix
above $B_H$ and below $s$ is allowed. A true test must stay true
under simultaneous action on the prefix and parameters
(\emph{covariance}), and under increasing the last coordinate alone.
At rank zero the latter operation extends the parameters. Comparisons
of cells and numerical tests have rank zero. Eligibility has rank six,
using the constant true test at the bottom.

Given a finite list $\Delta(\vec p,z)$ of tests, let
$r=1+\max_{A\in\Delta}\rk A$, using zero for the empty maximum.
The following test is called a command.
\begin{equation}\label{cmd}
 [z;\Delta](\vec p;T)\ \equiv\
 \forall J\in\act\ \bigl(JT_r<s\ \longrightarrow\
       \neg\exists z\ \bigwedge_{A\in\Delta} A(J\vec p,z;JT)\bigr).
\end{equation}
Here $z$ is a tuple of fresh parameters at $JT_0$. Each premise
uses its own prefix, and all required eligibility tests must be
listed. With no new parameters write $[\Delta]$ and put $KA=[A]$.
This is a rejection of $A$ under all permitted actions, a stronger
test than failure of $A$ at the given prefix. Composition proves
covariance of \eqref{cmd}, and raising its last coordinate only
reduces the range of actions.

Write $\Gamma\fa A$ if there are a number of edges and a minimum
height such that on every sufficiently high available chain of that
length, truth of $\Gamma$ at the start ensures truth of $A$ at the
end, with parameters extended. For $A=\bot$ this means that no
such chain starts with $\Gamma$. We say in this case that the
premises close. The two bounds may depend on the syntactic data,
but are uniform in the table, chain and parameter values.

\begin{lemma}[Compression]\label{rules}
Tests pass along edges. A command and an instance of all its premises
close immediately. If $\Gamma,\Delta(z)\fa\bot$ costs $m$ edges
and $z$ does not occur in $\Gamma$, then
$\Gamma\fa[z;\Delta]$ costs at most $m+1$ edges.
\end{lemma}
\begin{proof}
For a test of positive rank $r$ on $S\to T$ one may even start
with its last coordinate enlarged to $w$ with $S_r\le w<T_0$.
The position $r$ witness $Q$ takes the preceding entries to those
of $T$ and satisfies $Qw<QT_0\le T_r$. It acts on the old parameters
just by extension. Apply covariance and then increase the last
coordinate. At rank zero use extension directly. The identity action
proves immediate closure.

Suppose the asserted command fails at $T^{m+1}$, say by $J,z$.
Use the witness $Q$ at its rank $r$ for the composite edge
$T^0\to T^{m+1}$. Since
\[
 JQT^m_H<JQT^{m+1}_0\le JT^{m+1}_r<s ,
\]
we can apply $JQ$ to the entire first $m$ edges. The first $r$
entries of the new initial column coincide with those of
$JT^{m+1}$. The old parameters agree by \eqref{slots}. All premises
of the failed command have rank below $r$, so the very same $z$
works on this new initial column. The transported chain contradicts
the assumed closure.
\end{proof}

This proof also works in a family carrying extra data, provided
that consecutive subchains may be retained and rows applied
simultaneously to the chain and the data. The extra conditions must
be independent of $z$. We will specify the retained data when we use
this observation. Successive inferences add their edge counts.
Parallel ones take the maximum, since tests persist. Heights are
increased to cover every rank used. We will often \emph{branch} on
$A,B$ when $KA,KB\fa\bot$. Indeed if adding either $A$ or $B$
closes the current premises, compression supplies both $KA$ and
$KB$. In particular branching on $A,KA$ is allowed, since $KA$
conflicts with $KKA$.
\section{Labels and the two signs of a formula}\label{sec:one}

Here is the coding problem that determines the rest of the
construction. We want a structure $\HH$ with cells, labels in
cells, a ternary relation $R$ and an elementary self-embedding $h$.
For a label $x$ write $x<c$ when $\Cell(x)<c$. Given a formula
$\varphi(\vec p,u,y)$ and cells $d,hd<c$, we want a label $Z$ at
$c$ such that, for \emph{all} labels $x,y$,
\begin{equation}\label{one:target}
 R(Z,x,y)\ \longleftrightarrow\
 \Cell(x)\le d\ \land\ y<c\ \land\ \varphi(\vec p,hx,y).
\end{equation}
The map $h$ occurs here in the specification, outside the formula
$\varphi$. Taking $d=\bd$, fixing $x$ to be zero and ignoring $hx$
will give comprehension below $c$. Taking $\varphi$ to express
equality will give a restriction of the graph of $h$.

In a trial $P$ plays the role of $h$. The difficulty is that an
argument $x$ supplied much later need not have been available, even
as the image of another argument, when $Z$ was chosen. We first
describe all allowable labels independently of $\varphi$. We then
show that one of them can answer the required questions.

\subsection{Enumerating labels}

At the bottom cell the labels are precisely the numbers present,
written $\beta(n)$ when their role as labels matters. Each label
$X$ has two bits $S_1(X),S_2(X)$, regarded as rank zero tests,
and two readings $R^\pm(X,x,y)$ of rank two. Outside the range
$x,y<\Cell(X)$ the readings are respectively false and true.
The bottom bits are false and true as well. Define the lists of tests
\[
 H_X=(KS_1(X),S_2(X)),\qquad
 G_X=(H_X,E_{\Cell(X)}).
\]
We call these low and full qualification. Low qualification sees only
the first two entries of a column. Full qualification also checks
the cell. These two requirements are kept separate so that checking
inputs in a lower cell will not repeatedly increase the rank of a
reading.

At a fixed time and cell we will compare labels by a preorder
$\preceq$. For bottom labels it is numerical equality. In a positive
cell, $X\preceq Y$ means that in every slot, including the present
one, for every permissible prefix and pair of inputs, each reading
of $X$ implies the reading of $Y$ of the same sign. This definition
compares the readings, without comparing the two bits. By composition
of slots the preorder persists under action and extension.

Construct the domains in decreasing order of time. At a given time
$t$ start with the bottom cell and proceed in increasing order of the
last coordinate of positive cells. For a positive cell $c$ enumerate
the following finite data.
\begin{enumerate}
\item Choose the two bits and a pair of truth tables indexed by
$x,y<c$ and $t<t_1<t_2<s$. The latter are the current readings
on $(t,t_1,t_2)$.
\item For each slot $(v,J)$ with $v>t$ choose an already constructed
label in cell $Jc$ at time $v$. A slot with $v=t$ has $Jt=t$, so
$J$ fixes $[0,t]$ by strict increase up to $t$. Interpret such a
slot as the candidate itself, without entering a self-reference in
its data.
\end{enumerate}
Keep just the candidates satisfying the following tests.
\begin{enumerate}
\item The slots obey \eqref{slots}. The bits and the readings are
tests of the indicated ranks. Both readings are increasing in each
input for the preorder in its cell.
\item For $\Fix(L,a_c)$ and $Lt\le v<s$, at the same time, prefix
and inputs, require for either sign
\begin{equation}\label{back}
 R^\eps(X_{v,L},x,y)\ \longrightarrow\
 R^\eps(X_{v,\id},x,y).
\end{equation}
The lower cells are the same on both sides since $Lp_c=p_c$.
\item At every available column starting at $t$, whenever $X,x,y$
are fully qualified, the two rejections $KR^+,KR^-$ cannot both
hold. If the column has an available successor, the two readings
$R^+,R^-$ cannot both hold either.
\end{enumerate}
Remove duplicates. All preorders needed for the input tests are
already known at lower cells. Checking a rejection uses the candidate's
own fields, lower cells, and values at strictly later times. Thus
the recursion has no circular step. Finite products, enumeration of
function tables and filtering suffice. Induction in the indicated
order proves totality in $\PA$, without a bound on the size of these
domains in terms of the numbers present at $t$.

\begin{lemma}\label{back:order}
If $L$ fixes the cell of $X$ and $Lt<s$, then
$LX\preceq X|_{Lt}$.
\end{lemma}
\begin{proof}
This is immediate for numbers. For a positive cell $c$, fixing $a_c$
implies fixing everything below $a_c$. At any subsequent slot
$(v,J)$ compare the two labels by applying \eqref{back} to $JX$
with row $J\bat L$. This row fixes everything below $Ja_c$ and
$(J\bat L)J=JL$. Since $v\ge JLt\ge Jt$, the two values are precisely
the ones to be compared.
\end{proof}

\subsection{Interpreting formulas by tests}

Our auxiliary language has sorts for cells and labels. It contains
equality and order on cells, $\bd$, $\Cell$ and $R$. For the moment
it has no equality on arbitrary labels. On bottom labels it has
numerical equality, order, zero, and the graphs of successor,
addition, multiplication and exponentiation. There is also one
predicate $B_\delta$ for each bounded formula code $\delta$ of the
original language of arithmetic. Numerical predicates are false on
a tuple containing a nonbottom label. On bottom labels they use
actual arithmetic, even if intermediate values exceed $s$. Thus
$B_\delta$ does not evaluate formulas of the expanded language.
The zero constant denotes $\beta(0)$.

Associate to a formula $\varphi$ two tests $D_\varphi^+,D_\varphi^-$.
For $R$ use the two readings. All other atoms use the actual answer
and its negation. Negation exchanges signs. Conjunction and existential
quantification use the same construction. If the constituent signs
are $a_i,a'_i$, put
\begin{equation}\label{signs}
 D^+=K[z;G_z,(a_i)_i],\qquad
 D^-=[z;G_z,(Ka'_i)_i].
\end{equation}
For conjunction take two constituents and omit $z,G_z$. For an
existential quantifier take one constituent and bind $z$. Qualification
of a cell variable is just $E_z$. A number variable is a bottom
label, with automatic qualification. Other connectives can be expanded
in these three. Both signs are increasing in each free label at fixed
cell. For an atom this follows from the input test and the definition
of the preorder on the recording label. In \eqref{signs} the old
parameters pass through two reversals of implication.

Call $a,a'$ complementary if both $a,a'\fa\bot$ and
$Ka,Ka'\fa\bot$. This concerns sufficiently long chains. At a given column it is
possible that neither sign holds.

\begin{lemma}\label{sign:dual}
With fully qualified parameters the signs of a formula of depth $e$
are complementary, with a bound on the number of edges depending
only on $e$.
\end{lemma}
\begin{proof}
One edge suffices for atoms by the label tests. For ordinary atoms
the answer is unchanged under permissible actions. Negation makes
no change to a bound. Suppose the constituents have bound $m$.

If both signs in \eqref{signs} hold, temporarily add the qualified
input and all $a_i$. The conflict of $a_i$ with $a'_i$ gives
$Ka'_i$ by compression. The instance contradicts $D^-$. Abstract
the temporary premises by Lemma~\ref{rules}. The resulting command
contradicts $D^+$.

If both rejections hold, temporarily add the qualified input and
all $Ka'_i$. Branch successively on $a_i,a'_i$, using closure of
$Ka_i,Ka'_i$. A branch with $a'_i$ closes immediately. On the
all-positive branch the command inside $D^+$ conflicts with its
instance, so one compression gives $D^+$ and contradicts $KD^+$.
Abstracting the temporary premises gives $D^-$, contrary to $KD^-$.
There are at most two branches to decide successively. The rule of
Lemma~\ref{rules} gives the common bound $4m+5$.
\end{proof}

\subsection{Arguments whose cells are not yet eligible}

Let $u$ denote a pair of low-qualified labels, and let $E$ list the
eligibility of their two cells. For fixed fully qualified parameters
$\vec p$ define guarded signs of $\varphi(\vec p,u)$ by
\begin{equation}\label{guard}
             B^+=K[E,D_\varphi^+],\qquad
             B^-=[E,KD_\varphi^-].
\end{equation}
Here $E$ is a list of tests, with no new variable bound. It is
unrelated to the embedding axiom $E(m,\kappa)$. In the proof of
Lemma~\ref{sign:dual} use $E$ in place of $G_z$. Every appeal to
complementarity of the constituent then occurs under the temporary
assumption $E$. Thus $B^\pm$ are complementary even before the cells
are known to be eligible. With $E$ present, $B^\eps$ conflicts with
$D_\varphi^{-\eps}$ by the same argument. Fix a common bound $g$
for these closures, enlarging it if necessary.

For low-qualified pairs $u\preceq v$, with the order taken
componentwise, $KB^\eps(v)$ implies $KB^\eps(u)$ immediately.
For the other direction assume $KB^\eps(u)$ and temporarily add
$B^\eps(v)$. Complementarity and compression give $KB^{-\eps}(v)$,
hence $KB^{-\eps}(u)$. This closes with the first premise.
Compressing once more gives $KB^\eps(v)$ at a cost of at most
$2g+2$ edges. In particular, if all seven pairs in
\begin{equation}\label{cost}
 u=u_0\preceq u_1\succeq u_2\preceq u_3
             \succeq u_4\preceq u_5\succeq u_6
\end{equation}
are low-qualified, $B^\eps(u)$ and $KB^\eps(u_6)$ close within
$N=6(2g+2)$ edges. The specific six comparisons will arise from
moving the first argument through two different rows.
\section{Reading a relation on two short prefixes}\label{sec:reading}

We now construct a label for \eqref{one:target}. The data from an
early edge will determine all its later readings. The first two
coordinates of a new query locate a copy of the old source, and the
third bounds the part of the old target that may be used. We first
define the readings, then supply the two bits required for admission
to the label domain. Only after this will we verify the meaning of
the readings along a synchronized chain.

\subsection{The reading command}

Choose
\[
 b=1+\max\{6,\rk KB^+,\rk KB^-\}
\]
and take height at least $b+1$ and at least every other rank used
below. From an edge $O\to PO$ with row $P\in\act$ and parameters
at $O$ satisfying $d,Pd<c$, retain
\[
 \lambda=(O_{\le b},(PO)_{\le b},P,\vec p,d,c),\qquad
 r(\lambda)=(PO)_b .
\]
For $Lr(\lambda)<s$, apply $L$ to the prefixes and parameters and
replace $P$ by $L\bat P$. This defines $L\lambda$. The identities
\eqref{acteq} and \eqref{rowid} give composition. We include all
such images as possible sources of records. They need only the
indicated prefixes. In particular the remainder of an image column
may have saturated.

At $r(\lambda)<v<s$ the proposed record $Z(\lambda,v)$ is in cell
$c$. Its $(w,L)$ value is $Z(L\lambda,w)$. On the prefix
$t=(v,t_1,t_2)$ give $R^+,R^-$ the values false and true if
$\Cell(x)\nleq d$ or $y\not<c$. Otherwise $R^\eps(Z,x,y;t)$ holds
if there is a row $W\in\act$ with
\begin{equation}\label{read}
\begin{gathered}
 \Fix(W,a_c),\qquad WO_0=v,\quad WO_1=t_1,\qquad
 C=W(PO)_{\le b},\quad C_b<t_2,\\
 u=((W\bat P)x,y),\\
 {}[u_1,\ldots,u_6;\ \text{\eqref{cost}},\
             (H_{u_i})_{1\le i\le6},\,KB^\eps(W\vec p,u_6)](C;t_2).
\end{gathered}
\end{equation}
In the last line, $H$ on a pair means low qualification of both
entries. The comparison starts at $u_0=u$. This starting pair is
not itself tested for low qualification. The terminal bound in the
command is $t_2$ for either sign. Explicitly, for every $J$ with
$Jt_2<s$ we forbid six pairs at $JC_0$ satisfying the displayed
comparisons starting at $Ju$, their low qualifications and the last
rejection on $JC$. Each test uses just its own prefix. This is
\eqref{cmd} with a common enlarged last coordinate, even when the
ranks of the two signs differ.

The parameters $W\vec p$ and $y$ are extended to $C_0$.
Since $(W\bat P)WO_0=WPO_0$, the first argument starts at $v$
and ends at $C_0$. Moreover $W$ fixes the coordinates of
$\Cell(x)$ and $P\Cell(x)$, since $\Cell(x)\le d$ and $d,Pd<c$.
Thus the first argument has cell $P\Cell(x)$.

\begin{lemma}\label{read:test}
These readings are rank two tests, increasing in both inputs.
They satisfy \eqref{back}. If $L$ fixes everything below $v$,
the data $\lambda$ and $L\lambda$ give identical readings at every
common admissible time and in all subsequent slots.
\end{lemma}
\begin{proof}
Increasing the starting pair can only decrease the collection of
potential counterexamples to the command, by the first comparison
$u\preceq u_1$. Raising $t_2$ preserves the witness. For covariance
under $L$ use $L\bat W$. The new first argument agrees with the
transported one because
\[
         ((L\bat W)\bat(L\bat P))L=L(W\bat P).
\]
The command itself is covariant by composition. To pass from a
reading for $L\lambda$ to one for $\lambda$ when $\Fix(L,a_c)$,
use $WL$ in place of $W$. The lower range is unchanged and
$W\bat(L\bat P)=(WL)\bat P$. This proof works at any common
admissible time, even when it is too early to come by transport
from the proposed record at $v$.

Now suppose $\Fix(L,v)$. The data below $v$ are fixed, so only the
row index in $\lambda$ can change. At any time $v'$ of a possible
reading, a candidate $W$ satisfies
\[
                  v'=WO_0<C_0=WPO_0<Wv .
\]
This remains true if $Wv=s$. The row $W\bat L$ fixes everything
below $Wv$, so it acts trivially on labels at $v'$ and $C_0$ by
\eqref{slots}. Hence
\[
\begin{aligned}
 (W\bat(L\bat P))x
   &=((W\bat L)\bat(W\bat P))((W\bat L)x)\\
   &=(W\bat L)((W\bat P)x)=(W\bat P)x .
\end{aligned}
\]
After a further action $J$ the two sources are related by
$J(L\lambda)=(J\bat L)(J\lambda)$. The same reasoning uses
$\Fix(J\bat L,Jv)$. If $Jv=s$, that row is the identity.
Thus equality holds for the readings used in every later slot as
well as for those at the present time.
\end{proof}

\subsection{Storing and recovering qualification}

The criterion for being a legal label refers to clashes between
readings on fully qualified inputs. It would be circular to assume
our new record already satisfies it. We store evidence about clashes
at earlier prefixes. In the following commands $[x,y<c;\ldots]$
binds the two arguments and includes the lower-cell restrictions
and $H_x,H_y$ among the premises. Suppress the record argument and set
\[
 L_0=[x,y<c;R^+,R^-],\qquad
 D_1=KL_0,\qquad D_2=[x,y<c;KR^+,KR^-].
\]
Both $D_i$ have rank four, so their rejections need just six entries.
Define the two bits of the record by
\begin{equation}\label{store}
\begin{split}
 S_i(Z(\lambda,v))\ \longleftrightarrow\ \exists W\in\act\ \bigl(&
 \Fix(W,a_c)\land r(\lambda)<WA^c_0\\
 &{}\land WA^c_5<v\land D_i(Z;WA^c)\bigr).
\end{split}
\end{equation}
The last test uses the readings for the same data at time $WA^c_0$.
It makes no use of the bits being defined.

If $\Fix(L,a_c)$, truth of $D_i$ for $L\lambda$ implies truth for
$\lambda$ at the same common admissible prefix. Indeed, even after
a further action $J$, the row $J\bat L$ fixes everything below
$Ja_c$. The two ranges of lower inputs coincide. Apply the
$W\mapsto WL$ argument of Lemma~\ref{read:test} at the time of
the test. Each reading occurs inside two commands in $D_i$, so
the two reversals preserve the direction of implication. This
argument does not require a preimage for the earlier time.

The bits persist under extension, and covariance uses $L\bat W$
as the new witness. If $\Fix(L,v)$, the last part of
Lemma~\ref{read:test} applies at the earlier times used in
\eqref{store} and to every subsequent reading there. The bits
therefore agree for the two sources, also in further slots.

\begin{lemma}\label{extract}
Suppose $E_c(T)$ and $r(\lambda)<T_0$. Then for $i=1,2$,
\[
 \begin{aligned}
 D_i(Z;T),\quad T\to V&\quad\Longrightarrow\quad S_i(Z(\lambda,V_0)),\\
 S_i(Z(\lambda,T_0))&\quad\Longrightarrow\quad \neg KD_i(Z;T).
 \end{aligned}
\]
\end{lemma}
\begin{proof}
Let $Q$ witness eligibility. For the first assertion store with
$W=Q$, since $QA^c_j=T_j$ through $j=5$ and $T_5<V_0$.
For the second take a witness $W$ of \eqref{store}. Then
\[
                    QWA^c_5<QT_0\le QT_5\le T_6<s.
\]
Transport the stored test by $Q$ to $QWA^c$. The preceding
implication for $D_i$ lets us change the source from $Q\lambda$
back to $\lambda$. Put $I=Q\bat W$. It fixes everything below
$Qa_c=T_0$, and $IT_j=QWA^c_j$ for $j\le5$. Thus the action of
$I$ on the record gives just its extension, by the slot comparison
already proved for its fields. This exhibits a failure of $KD_i$.
\end{proof}

\begin{prop}\label{record:legal}
The proposed records occur in the original enumeration of labels.
In a chain carrying their source data, $E_c,L_0,D_2$ give full
qualification of the record after at most two more edges.
\end{prop}
\begin{proof}
Suppose first that all three labels are fully qualified and the two
readings hold. In the lower range the images of the two inputs
contradict $L_0$ at every allowed action, so $D_1$ holds. If there
is a successor, Lemma~\ref{extract} gives $S_1$ there, contradicting
the transported $KS_1$. If both rejections hold, the same use of
the two inputs gives $KD_2$, contradicting $S_2$ by the second
part of that lemma. Outside the lower range the constant answers
already satisfy both conditions.

Now descend on $v$. The strict future slots already have legal label
indices. Their composition follows from the action on source data.
The bits and readings agree in fixed slots by the preceding
calculations. More explicitly, equality of two records at a time is
checked on the fields there and on the indices at strictly later
times, where the induction hypothesis and removal of duplicates
apply. Hence the self slots require no additional choice. This proves
that all three tests of the enumeration hold.

Finally $D_2$ stores $S_2$ in one edge. Since $L_0$ conflicts with
$D_1$, one compression gives $KD_1$ in one edge. At that point
$S_1$ is impossible by Lemma~\ref{extract}. A further compression
gives $KS_1$. In these applications the source and the inequality
$r(\lambda)<T_0$ persist under extension and simultaneous action.
Eligibility passes along the edges, giving $G_Z$.
\end{proof}

\subsection{Comparison on a synchronized chain}

There are two uses of the same calculation. When introducing a
record we have a synchronized chain starting at $O$. When using it
later we have retained only the source edge $O\to PO$, a possibly
composite edge $PO\to U$, and a synchronized tail starting at $U$.
There need be no specified intermediate iterates of $P$ between
$PO$ and $U$.

\begin{prop}\label{qualification}
Given fully qualified $\vec p,d,c$ at $O$ with $d,Pd<c$, the
record $Z$ is fully qualified after a uniformly bounded number of
synchronized edges starting at $O$. For the reading assertion
keep the same hypotheses at $O$. Between $O$ and $U$ we need only
$O\to PO\to U$, with a synchronized tail starting at $U$.
Assume full qualification of this record at $U$ and take fully
qualified inputs $x,y$ there with $\Cell(x)\le d$ and $y<c$. The reading
$R^\eps(Z,x,y)$ at $U$ and the sign
$D_\varphi^{-\eps}(\vec p,Px,y)$ at $PU$ close in a uniformly
bounded further segment.
\end{prop}
\begin{proof}
Begin with $O\to PO\to U\to T=PU$ and keep the range
restrictions on $x,y$. Initially require only low qualification of $x,y$ at $U$. At $T$ write $x'=Px$ and abbreviate
$B^\eps(\vec p,x',y)$ and $R^\eps(Z,x,y)$ by $B^\eps$ and
$R^\eps$. The label $x'$ is low-qualified by covariance and its
cell lies below $c$. We prove two closures at $T$.
\begin{equation}\label{two:clashes}
 B^\eps,KR^\eps\fa\bot,\qquad
 R^\eps,KB^\eps\fa\bot .
\end{equation}
Here the family of chains starting at $T$ carries the past
$O\to PO\to U\to T$, the low-qualified inputs at $U$ and the
pairing $x'=Px$ at $T$. On advancing the start, keep its immediate
predecessor as the new $U$. Compose the edge from $PO$, and
extend $x,y$ to this predecessor. By \eqref{slots} the image of
the extended $x$ is the extension of $x'$. Under an action $J$
all the earlier columns have images, and the new shift $J\bat P$
satisfies $(J\bat P)J=JP$. Thus compression preserves the data
in both closures. When we later abstract $x,y$ at $U$, only the
earlier edge, the record source and the synchronized tail are
retained, independently of these fresh inputs.

\emph{From a guarded sign to a reading.}
Take $T=T^0\to\cdots\to T^N\to F$, with $N$ as in \eqref{cost}.
Use the position two witness $W$ for $O\to F$. It fixes everything
below $O_0$, sends $O_0,O_1$ to $F_0,F_1$, and satisfies
\[
                     WT^N_H<WF_0\le WF_1\le F_2 .
\]
Thus $W$ is a candidate in \eqref{read} at $F$, including the
bound on $C_b$. The parameters $\vec p$ are merely extended.
Since $W$ fixes the cells of $x,y,x'$, Lemma~\ref{back:order} gives
\[
          Wx'=(W\bat P)Wx\preceq (W\bat P)x,\qquad Wy\preceq y .
\]
To specify the slots, $x$ starts at $U_0$ and is extended to
$F_0=WO_0$ for the query. Put $D=W\bat P$. Then $DF_0=C_0$,
$WU_0\ge F_0$ and $D(WU_0)=WT_0$. At time $WU_0$ compare
$Wx\preceq x|_{WU_0}$. Applying $D$ gives, at $WT_0$,
\[
              Wx'\preceq D(x|_{WU_0})
                  =\bigl(D(x|_{F_0})\bigr)|_{WT_0}.
\]
The last equality is the composition law \eqref{slots}.

Suppose the command in \eqref{read} fails at $F$. Its witnessing
action $J$ has $JF_2<s$, so the segment through $JWT^N$ exists.
At $JWPO$ introduce the six counterexample pairs. Their comparisons,
low qualifications and last rejection pass to $JWT$. There the
transported pair $J(Wx',Wy)$ is low-qualified and has the guarded
sign by covariance. Moreover
\[
                J(Wx',Wy)\preceq Ju\preceq u_1
\]
where the rightmost pair is extended from the failed command.
Use the composite comparison as the first of the six in
\eqref{cost}. The remaining $N$ edges now give a contradiction.
This avoids any need to assume even low qualification of the starting
pair in the command. Therefore $F$ has the reading, which conflicts
with the rejection carried from $T$.

\emph{From a reading to a guarded sign.}
Here we exhibit a forbidden instance on short prefixes. Let $W$
witness the reading at $T$, put $A=WO_{\le b}$ and
$C=W(PO)_{\le b}$, and choose the position $b+1$ witness $Q$ of
$O\to T$. Set
\[
 I=Q\bat W,\qquad J=Q\bat P,\qquad
 M=I\bat J=Q\bat(W\bat P).
\]
We have $QC_b<QT_2\le QT_b\le T_{b+1}<s$. In particular $Q$
is an allowed action in the reading command. Its parameters and
starting pair are $I\vec p$ and $(M(Qx),Qy)$, since $IQ=QW$
and $Q$ merely extends the original parameters.

For $0\le i\le b$, use $QO_i=T_i$ to get
\[
 IT_i=QA_i,\qquad JT_i=QPO_i,\qquad M(QA_i)=QC_i .
\]
For $i=0,1$ we also have $QT_i=(Q\bat Q)T_i=QA_i$ since
$WO_i=T_i$. Apply $I$ to the rejection $KB^\eps$ and pass it
from $QA$ to $QC$. This gives $KB^\eps(I\vec p,Ix',Iy)$.
Rank zero passes by extension. For a test of positive rank
$1\le a\le b$ this passage uses the rank $a$
argument of Lemma~\ref{rules} on the two prefixes. If $D$ witnesses
position $a$ of $O\to PO$, the row $(QW)\bat D$ sends the first
$a$ entries of $QA$ to those of $QC$, fixes everything below
$QA_0$, and takes $(QC)_{a-1}$ at most to $(QC)_a$. These facts
follow by applying $QW$ to the witness equations, all of whose
required values are bounded by $QC_b$. We never need $QT_H<s$.

At $QC$ use the seven pairs in the following array, one pair
per column. In the third column we have $M(Ix)=I(Jx)$.
\begin{equation}\label{six}
\setlength{\arraycolsep}{3pt}
\begin{array}{c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c}
 M(Qx)&\preceq&Mx&\succeq&M(Ix)&\preceq&Jx&\succeq&Qx'&\preceq&x'&\succeq&Ix'\\
 Qy&\preceq&y&\succeq&Iy&=&Iy&=&Iy&=&Iy&=&Iy
\end{array}
\end{equation}
Before the action of $M$, the comparisons of $Qx,x,Ix$ and of
$Qy,y,Iy$ are at $QA_0=QT_0$. The value $Jx$ starts at
$QPO_0<QA_0$ and is extended when required. For the first two
comparisons of the top row use Lemma~\ref{back:order} at $QA_0$
and act by $M$, which takes this time to $QC_0$. The rows $Q,I$ fix the required cells,
since $Q$ fixes everything below $O_0$ and $I$ fixes everything
below $Qa_c=a_c$. The cell of $Jx$ is $P\Cell(x)$, as $Q$ fixes
both source and target cells. Thus $I(Jx)\preceq Jx$ also follows.
For the middle comparison observe that $Jx$ can be computed starting
at $T_0$. We have $QU_0>T_0$ and $JQU_0=QT_0=QA_0$.
Apply $J$ at $QU_0$ to $Qx\preceq x$. This gives
$Qx'=JQx\preceq Jx$. The remaining comparisons follow directly
from Lemma~\ref{back:order}.

We still have to check low qualification in \eqref{six}. The rows
$Q,I,Q\bat Q$ send the first two positions of $T$ to those of
$QA$. The last row fixes everything below $T_0$, so we get the
$Q$ and $I$ images and the unaltered extensions of $x,y,x'$.
Acting by $M$ gives the first three entries of the first chain
at $QC$. For $Jx$ we initially have low qualification at $QPO$.
Let $D$ be the first witness of $PO\to T$. Then $Q\bat D$ fixes
everything below $QPO_0$, takes the first entry to $QA_0$ and
satisfies
\[
          (Q\bat D)QPO_1=QD(PO)_1<QDT_0\le QT_1=QA_1 .
\]
This passes low qualification to $QA$, and from there to $QC$.
The two chains now end at the transported rejection. This contradicts
the command and proves the second closure.

\emph{Qualification and the asserted meaning.}
Compression of \eqref{two:clashes} gives
$KR^\eps\fa KB^\eps$ and $R^\eps\fa KKB^\eps$. If both rejections
of the readings hold, the guarded rejections close. If both readings
hold, branch on $B^+,B^-$. On either branch the guarded sign implies
rejection of the opposite sign by complementarity and compression,
contradicting the corresponding double rejection. Hence both kinds
of clash close for low-qualified inputs at $U$, by first passing one
edge to $T$. Outside the specified range the constant readings give
the same conclusions.

At the column immediately following $PO$ abstract the two fresh
inputs in these closures. This supplies $L_0,D_2$. Eligibility of
$c$ persists from $O$, so Proposition~\ref{record:legal} supplies
full qualification. All costs are uniform. For example the first
closure in \eqref{two:clashes} uses $N+1$ edges and the second uses
none. Two rejections of readings therefore close from $T$ in
$N+2+g$ edges, since the two inferences to guarded rejections
run in parallel. For two readings, one edge gives the two double
rejections. A branch with either guarded sign then closes in at
most $g+1$ further edges. Compressing the branches and closing the
two guarded rejections uses at most another $1+g$ edges. This
total of $2g+3$ is at most $N+g+2$. Add one edge from $U$ to
$T$, one for abstracting the inputs, two for storage and two from
$O$ to $U$. Thus $N+g+8$ edges from $O$ suffice.

Finally, for fully qualified inputs at any retained $U$, the cell guards hold at $T$ also for $Px,y$. The opposite
formula sign gives $KB^\eps$ by \eqref{guard} and compression.
This contradicts the reading by the second closure, as required.
\end{proof}
\section{A structure from arbitrarily long failing trials}\label{sec:model}

Keep the data of Theorem~\ref{finite:witness} fixed and assume its
conclusion fails. At each length there is then a trial admitting
some $x$ for which
\begin{equation}\label{bad}
            \neg\exists\vec y<s\quad
                  \Tr_{\rm bd}(\theta,\vec a,x,\vec y).
\end{equation}
Introduce a bottom name $u$ for this input. Its actual numerical
value may change from one trial to the next. Retaining the name
will let us apply the given proof to the right input at the end.

\subsection{Decisions with finite support}

A condition consists of a finite list of names with sorts and a
finite list of requirements. A realization of length $\ell\ge1$
uses a failing trial of that length, with first two columns $U,T$.
It assigns the names at $U$, with $u$ denoting $\beta(x)$, and
has height sufficient for all tests and record constructions in the
condition. We use three kinds of requirements.
\begin{enumerate}
\item Ordinary tests built from the cell, number, qualification and
reading tests by \eqref{cmd}. Every name must be fully qualified.
\item A pairing $(X,X')$ requires $PX=X'|_{T_0}$.
\item A record requirement names the formula and parameters of
\eqref{one:target}, the cells and the resulting label. It requires
an earlier available edge $O\to PO$ with $PO\to U$. The parameters
and cells $\vec p,d,c$ there are fully qualified, satisfy $d,Pd<c$,
and extend to the specified values at $U$. The result at $U$ is
$Z(\lambda,U_0)$. Distinct records can use distinct earlier edges.
\end{enumerate}

Call the condition open if it has a realization at every positive
length. This is a fixed arithmetic predicate. The label domains are
enumerated before evaluating formulas, the tests are evaluated by
syntax recursion, and proposed records are located in those same
domains. The initial condition names $\cc<\ddc$ with their pairing,
the bottom cell, zero and $u$. We use the distinguished cells of
the trial for these first two names. The bottom cell and bottom
labels can be paired with themselves. This condition is open by
assumption.

Truncating the end of a realization preserves its requirements.
We may also move its starting point forward, retaining a positive
length. Extend the old names, use slot composition for each pairing,
and compose the intervening edges for each old record. The trial's
distinguished cells remain eligible and the input remains present.
A simultaneous action $J$ preserves the trial and requirements as
well, with shift $J\bat P$, transported earlier data and the same
$s,x$. Indeed $J$ fixes $B$, and $\Fix(P,p_{\cc})$ transfers to
$\Fix(J\bat P,Jp_{\cc})$. In both operations \eqref{bad} is unchanged.

We now show that each of the following requests can be met by an
open extension.
\begin{enumerate}
\item For any command $[z;\Delta]$ on named parameters, either add
the command or introduce fresh names for $z$ and add all of
$\Delta$. For a nonempty binding require that $\Delta$ include
full qualification of the new names. For a numerical binding the
bottom domain is understood, with a constant true qualification
test of rank zero. If the witness extension fails at length $m$,
take an old realization as long and high as needed. At column
$m+1$, counting from zero, the command must hold. Otherwise the
compression construction transports the first $m$ edges, including
the old requirements, to a realization with the proposed witnesses.
The retained length $m\ge1$ provides the pair needed for the old
pairings. Truncating the beginning through $m+1$ edges leaves an
arbitrarily long tail on which the command holds.
\item Pair any name $X$ with a new name. At the next column use
$PX$ for that name and discard the first edge. Covariance gives
qualification, and the pairing at the new first edge follows from
\eqref{slots}.
\item Given the formula and the parameters for a record, wait until
$d$ has a paired name $hd$ and the comparisons $d,hd<c$ have
been obtained. Use the current first edge as the retained edge.
The pairing ensures $Pd=hd$ as cells. Proposition~\ref{qualification}
gives a uniform number of edges to discard before introducing the
fully qualified record.
\end{enumerate}

Number the names and requests by natural numbers, allowing repeated
parameters. At round $n$ inspect requests $0,\ldots,n$ in order and
meet each ready, unprocessed request by the least coded legal open
extension of the indicated kind. For a record request, readiness requires that
the paired name and
both comparison tests have already been added. The unbound requests
for the rejections of these tests decide the comparisons. Openness need not
be decidable. Induction in $\PA$ gives a unique finite history
through each step, by least-number search for a fixed arithmetic
predicate. Every request whose prerequisites are present is eventually
met. No infinite sequence is being taken as a set parameter.

Write $\Vdash A$ if the test $A$ has been added at some stage.
Any internally finite list of selected requirements has common
realizations of arbitrarily large length and height. Collect the
stages and use their maximum. The first kind of request gives
\begin{equation}\label{decision}
 \Vdash[z;\Delta]\quad\longleftrightarrow\quad
 \text{no tuple of names makes all members of $\Delta$ selected}.
\end{equation}
Indeed the alternatives cannot coexist, by the identity action in
a common realization. This applies to the commands with qualified
bindings just described and to all unbound commands. In particular
exactly one of $A,KA$ is selected. Uniform finite consequences of
selected tests are selected, since otherwise the rejection of the
conclusion would pass along a sufficiently long common realization.
Lemma~\ref{sign:dual} gives exactly one selected sign of every
formula. Use its positive sign for satisfaction. Negation exchanges
the signs. Applying \eqref{decision} twice to the positive sign in
\eqref{signs} gives precisely conjunction and existential quantification.

Every label has a name for its cell, any two cells have a common
strict upper cell, and every number has a successor name. To see
this, suppose the appropriate command denying a witness were selected.
Carry it forward two edges. For the cell use the actual cell with
eligibility from the label. For an upper cell use the construction
after \eqref{elig}. For the successor use Lemma~\ref{short:edge}
at the first column and the fact that the next starting time is
above its last coordinate. The identity action now contradicts the
command.

\subsection{Equality and the elementary map}

Identify cell names with selected equality. Common realizations
give congruence and uniqueness of the cell of a label. For label
names $x,y$ define $x\simeq y$ to require equal cells, numerical
equality if that cell is bottom, and interchangeability in each of
the three places of $R$. For example, the first condition on $R$ is
\[
             \forall a,b\,(R(x,a,b)\leftrightarrow R(y,a,b)).
\]
These conditions are formulas of the language already interpreted.
They define an equivalence relation preserving every atom.
Equal bottom values already give interchangeability, since in a
common realization they are the very same label and opposite signs
would close.

Choose least numbered representatives to form $\HH$. Expand label
equality in formulas by $\simeq$, and use the selected signs for
the resulting formulas. This gives an arithmetic satisfaction
predicate $\Sat_{\HH}$. Induction on codes shows that changing
representatives leaves satisfaction invariant. At an existential
step replace the witness by its representative. In the same
induction, substitution is verified by updating the indicated
assignment after renaming bound variables. Iterating the quantifier
equations by induction on a block length gives the corresponding
equations for lists of witnesses. These observations also apply to
the relativizations and quotient interpretations used below.

\begin{lemma}\label{model:h}
Pairings induce an elementary self-embedding $h$ of $\HH$.
It sends $\cc$ to $\ddc>\cc$ and fixes all cells and labels below
$\cc$ pointwise. Every instance of \eqref{one:target} holds for
a suitable $Z$ at $c$.
\end{lemma}
\begin{proof}
Take the selected signs of a formula on a tuple and on a paired
tuple, and all the pairings, into a single sufficiently long
realization. Act on the original sign by $P$ and pass the other
sign along the first edge. Their parameters now agree, so the
signs cannot be opposite. Applying this to equality gives a
well-defined injection, independent of the paired names, and
applying it to arbitrary formulas gives elementarity.

Coordinates of cells below $\cc$ are fixed by $\Fix(P,p_{\cc})$.
For a label $X$ there Lemma~\ref{back:order} gives
$PX\preceq X|_{T_0}$. Take a formula with arbitrary other parameters
and pass its sign at the paired name to $T$. Monotonicity permits
replacing that argument by the extension of $X$, leaving all other
parameters unchanged. Thus the paired and original names cannot
have opposite signs in that formula. The formula expressing
equivalence to the original name proves that the label is fixed.

Once $x,y$ have appeared, take a paired name for $x$. Put this
pairing, the old record requirement and the two selected signs to
be compared in a common realization. It supplies the retained edge
$O\to PO$, the edge to the current $U$, and the full qualification
of $Z$ there. We may take the synchronized tail as long as needed. At the second
column the
extended paired name is $Px$. Proposition~\ref{qualification}
rules out opposite signs in the indicated range, and outside it
the reading is constant. This proves \eqref{one:target}.
\end{proof}

Two consequences will be used repeatedly. For any positive cell $c$
and any auxiliary formula $\psi$ with parameters, a label at $c$
represents exactly the desired lower labels.
\begin{equation}\label{sep:raw}
       P_0(Z,y):=R(Z,0,y)\quad\longleftrightarrow\quad
                               y<c\land\psi(y).
\end{equation}
Use $d=\bd$ and ignore the image argument. For a graph use equality
in \eqref{one:target}. To restrict the graph to $x<d$, take $c$
strictly above both $d,hd$ and require in addition $hx<hd$ in
the formula on the image argument. Elementarity gives exactly
the desired restriction.

\subsection{Induction in the bottom cell}

\begin{lemma}\label{arith}
The bottom numbers satisfy induction with parameters for every
auxiliary formula. Their arithmetic operations are total, and
$B_\delta$ agrees with evaluation of $\delta$ in this arithmetic.
Every internally finite list of selected signs of numerical atoms,
including the predicates $B_\delta$, has a
common numerical realization in a trial satisfying \eqref{bad}, with
all named numbers strictly below that trial's level $s$.
\end{lemma}
\begin{proof}
Let $a_i$ be the positive test for an auxiliary formula $A(i)$.
If the base and induction step hold but $A(n)$ fails at a named
number, \eqref{decision} selects the three tests
\begin{equation}\label{step}
        a_0,\qquad Ka_n,\qquad
        [i,j;\operatorname{Succ}(i,j),a_i,Ka_j].
\end{equation}
Choose a common realization with first column $T$. In the rest
of this paragraph $n$ means the actual value there. Put
$r=\rk(a_i)+1$ and require $H-1\ge r+1$. The case $n=0$
is an immediate contradiction. Otherwise use the $n$ short
edges of Lemma~\ref{short:edge} starting at $T^-$. The full
chain did not have to be chosen longer than $n$.

Along these short edges carry the command and $a_0$ forward while
lowering the subscript of the rejection by one at each step.
Specifically, given $Ka_{i+1}$, test $Ka_i$ with its last coordinate
enlarged from position $r$ to position $r+1$ of the current
short column. Every action unsaturated there transports the whole
command in \eqref{step} and $Ka_{i+1}$. Both numbers are present
since they are at most $n$. Were $a_i$ true after the action, the
identity instance would violate the transported command. The enlarged
test therefore holds. The edge argument in Lemma~\ref{rules}
passes it to the next short column at its ordinary rank. At the
end $Ka_0$ conflicts with $a_0$. This proves induction.

The common realization assertion follows by collecting stages.
It gives the quantifier-free laws of discrete order, uniqueness of
operation values and the recursion equations whenever the indicated
values exist. Each nonzero number has a predecessor, since otherwise
the command excluding one fails on the actual initial segment.
Successor is total as proved above. For addition use induction on
the second input. At zero the first input works, and a successor of
the preceding sum satisfies the next addition atom by common
realization. The same argument gives multiplication by using addition,
and exponentiation by using multiplication.

Finally induct on the bounded code $\delta$. Term values, atomic
comparisons and Boolean steps are verified in one common realization.
Suppose $B_{\exists i<t\,\psi(i)}$ holds and name the term value
$w$. If there is no name $i<w$ satisfying $B_\psi$, the command
excluding one is selected. Realize it with the positive predicate
and all steps of the term evaluation. The actual witness is below
$w$, hence present, and violates the command at the identity.
The converse uses a common realization with a named witness.
Bounded universals follow by duality.
\end{proof}
\section{Interpreting sets in adjacent segments}\label{sec:quotient}

There are two distinct identifications in the construction. Passing
to $\HH$ identified names that could be substituted in the auxiliary
language. Now different labels may still encode the same set. We
remove this ambiguity by matching their members recursively, using
relations that can be coded before ordered pairs of sets are available.

On the labels of $\HH$ put
\[
 x\mathrel{\epsilon}X\quad\longleftrightarrow\quad
 P_0(X,x)\ \lor\
 \bigl(\Cell(x)=\Cell(X)=\bd\ \land\ x<_{\rm num} X\bigr).
\]
Here $<_{\rm num}$ is numerical order on the bottom cell.
Write $X^\circ$ for the row of $\epsilon$-members of $X$. In this
section write $c_i=h^i\cc$ and $B_i=\{x:\Cell(x)<c_i\}$ for the
successive label segments. The earlier base column plays no role here.
The $c_i$ increase strictly, so the $B_i$ are nested. Each is
transitive for $\epsilon$, since a member is in a lower cell or
both labels are bottom. Comprehension \eqref{sep:raw} with the
always true formula gives $U_0$ in cell $c_0$ whose row is $B_0$.
With $U_i=h^iU_0$ we have $U_i\in B_{i+1}$ and $U_i^\circ=B_i$.

\begin{lemma}\label{two:levels}
For the language of equality, $\epsilon$ and $R$, both inclusion
and $h$ are elementary from $B_i$ to $B_{i+1}$. If $s\in B_i$,
each subclass of $s^\circ$ defined by an auxiliary formula with
arbitrary parameters in $\HH$ is the exact row of some label in
$B_i$. Each such relation on $s^\circ\times s^\circ$ is represented
there by $R(Z,x,y)$ for some $Z\in B_i$.
\end{lemma}
\begin{proof}
Relativize in $\Sat_{\HH}$ to cells below $c_i$.
Elementarity of $h$ immediately gives the assertion for its
restriction. Since it fixes $B_0$ pointwise, $B_0\prec B_1$.
For each formula code, universally close the equivalence between
the two relativizations for all assignments in $B_0$. Apply $h^i$
to this statement with cutoffs $c_0,c_1$ to get the other inclusions.

First take $s\in B_0$. To prove the existence of a code in $B_0$,
apply $h$ to the proposed existence statement. It suffices to give a
code in $B_1$ for the image parameters. The point $s$ is fixed.
For a unary class use \eqref{sep:raw} at $c_0$ with the extra
conjunct $x\mathrel{\epsilon}s$. This gives an exact row, since
every member of $s$ is below $c_0$. For a binary relation take
$d=\Cell(s)$ and $c=c_0$ in \eqref{one:target}. Then $hd=d$ and
every $x\in s^\circ$ satisfies $hx=x$ and $\Cell(x)\le d$, including
when $s$ is bottom. This realizes the given relation on the square.
Reflect back, then universally quantify over $s$ and all the
auxiliary parameters before applying $h^i$. The resulting assertion
allows arbitrary parameters again at each level.
\end{proof}

\subsection{Well-founded representatives and bisimulation}

Work inside $B_i$ in the indicated relational language. Any finite
list of points has an exact row and is contained in a transitive
row. For the former use comprehension at $c_i$ in the next segment
and for the latter use $U_i$ there, then reflect existence by the
elementary inclusion. Unions of finitely many rows and the row
of members of members of a given row are obtained in the same way.
A relation code consists of two variables $s,Z$ and stands for
$R(Z,x,y)$ restricted to $s^\circ\times s^\circ$.
Lemma~\ref{two:levels} supplies all definable relations on such a
square. There is no use of internal ordered pairs at this stage.

Define $W$ separately in each $B_i$ by the same formula
\[
 W(x)\ \longleftrightarrow\
 \neg\exists s\bigl(x\in s^\circ\land
        \forall v\in s^\circ\ \exists u\in s^\circ\
                                 (u\mathrel{\epsilon}v)\bigr).
\]
Call a row witnessing failure a bad row. If $x$ lies in a bad row,
one of its members lies in that same row. Conversely, if a member
lies in a bad row, adjoining $x$ to it gives a bad row containing
$x$. Consequently $W(x)$ holds precisely when all members of $x$
satisfy $W$. Every nonempty definable class of $W$ points has an
$\epsilon$-minimal point. Otherwise intersect it with a transitive
row containing one of its points. The intersection is coded, and
transitivity makes it a bad row.

A coded relation is a bisimulation if for every related pair
each member on either side has a related member on the other side,
in the corresponding order. Write $x\sim y$ if some coded
bisimulation contains $(x,y)$. The diagonal on a transitive row is
a bisimulation. Inverses and composites preserve the matching
property and are codable. For composition take a transitive row
containing both domain labels, so it includes every point in their
rows, and code the composite on its square. Hence $\sim$ is an
equivalence relation. Moreover
\begin{equation}\label{bisim}
 x\sim y\quad\longleftrightarrow\quad
 \{[v]:v\in x^\circ\}=\{[w]:w\in y^\circ\}.
\end{equation}
The forward implication follows by matching. For the converse take
a common transitive row containing $x,y$. Restrict $\sim$ to its
square and add the pair $(x,y)$. Every pair already in the
restriction has matches there by transitivity. The hypothesis gives
matches for the added pair. Code this definable bisimulation.

The predicate $W$ is invariant under $\sim$. Otherwise take an
$\epsilon$-minimal $W$ point having a non-$W$ equivalent. Its
equivalent has a non-$W$ member. Matching supplies a member of
the original point with the same defect, contradicting minimality.

Interpret $N_i=W/{\sim}$ in $B_i$. Membership in $[x]$ means
equivalence to a member of $x^\circ$. Translate equality by $\sim$
and restrict quantifiers to $W$. Equation \eqref{bisim} gives
extensionality and independence of representatives. The interpretation
uses fixed formulas, so both inclusion and $h$ induce elementary maps
$N_i\to N_{i+1}$. We identify old classes with their images under
inclusion. Its range is transitive, since all members of an old
representative are already present in the old segment. Least
representatives can be used for external arithmetic coding. An
internal definition always ranges over all appropriate representatives.

\subsection{How the next segment bounds sets}

\begin{lemma}\label{zf}
Each $N_i$ satisfies all axiom codes of $\ZF$.
\end{lemma}
\begin{proof}
The empty row, two-point rows and the row of members of members
give empty set, pairing and union. Each satisfies $W$ by the
member criterion. Separating on a row by the translated formula
gives separation. For foundation take all $W$ representatives of
members of a given nonempty set. An $\epsilon$-minimal one represents
a member disjoint from that set. Indeed, a class in the intersection
would have a representative in its row, which would belong to the
same definable class of representatives.

Inside $B_{i+1}$ restrict $U_i^\circ$ to points satisfying $W$
there and take an exact row for this restriction. Its class $Y_i$
in $N_{i+1}$ is a transitive set whose members are exactly the
image of $N_i$. Here the two interpretations of $W$ and $\sim$
agree on old arguments by elementary inclusion. As the old structure
contains the empty set and is closed under successor, $Y_i$ is
inductive. Existence of an inductive set reflects to $N_i$.

Suppose a formula with parameters in $N_i$ defines a unique output
for each input in $a\in N_i$. In $N_{i+1}$ this remains true.
Every input is old by transitivity, and its old output still
satisfies the formula. Uniqueness forces all the outputs to lie
in $Y_i$. Separation on $Y_i$ now gives the range. Reflect its
existence to $N_i$. This proves replacement for each formula code.

For power set consider $[x]\in N_i$ and an arbitrary
$[z]\subseteq[x]$ in $N_{i+1}$. On $x^\circ$ form the subclass
\[
 \{u\in x^\circ:\exists v\in z^\circ\
                  (u\sim v\text{ as computed in }B_{i+1})\}.
\]
This is defined in $\HH$ with parameters including $c_{i+1},z$.
By Lemma~\ref{two:levels} it has an exact row in $B_i$. The row
satisfies $W$, and its class in the next structure is precisely
$[z]$, by the subset hypothesis. Thus every such subset lies in
$Y_i$. Separating all of them on $Y_i$ gives the power set, whose
existence again reflects.
\end{proof}

\subsection{An embedding graph at a prescribed order}

The construction of $Y_i$ is preserved by $h$, so $hY_i=Y_{i+1}$.
Inside $N_{i+1}$ put $\kappa_i=Y_i\cap\Ord$. Then
\begin{equation}\label{rankmodel}
                         Y_i=V_{\kappa_i}.
\end{equation}
Indeed the ordinals of the transitive set $Y_i$ form an initial
segment containing $\omega$ and closed under successor, by
elementarity of the old structure. The rank of each old set is
old, as is the cumulative rank at each old ordinal, since these
objects are uniquely defined by pure formulas. This proves the two
inclusions in \eqref{rankmodel}. Once established, the equality
persists at all later levels. Also $Y_i\in Y_{i+1}$, so
$\kappa_i<\kappa_{i+1}$ and $h\kappa_i=\kappa_{i+1}$. Every member
of $Y_0$ is fixed.

Fix any $m$ of the surrounding arithmetic. In $N_{m+3}$ we need a
set function with domain $A=Y_{m+1}$ and codomain $A'=Y_{m+2}$.
The map $h$ on classes is still external to this structure. We now
make its exact graph a set. Take the record $Z$ of
\eqref{one:target} for equality, using $d=c_{m+1}$, $c=c_{m+3}$.
Use $Z$ only as an exterior parameter in comprehension at $c_{m+2}$.
Collect the $p\in B_{m+2}$ satisfying
\[
\begin{split}
 \exists x\in B_{m+1}\ \exists y\in B_{m+2}\ \bigl(&W(p)\land W(x)
        \land W(y)\land R(Z,x,y)\\
        &{}\land [p]=\pair{[x],[y]}\bigr).
\end{split}
\]
Here $W$ is evaluated in $B_{m+2}$ and the last equality translates
the Kuratowski pair $\{\{[x]\},\{[x],[y]\}\}$ in $N_{m+2}$.
Pairing is available by Lemma~\ref{zf}. Every required pair has
a representative there. Equivalent inputs have equivalent images,
and we have collected all representatives of the pairs selected
this way. The row belongs to $B_{m+3}$ and is a $W$ point. Its
class is the desired function $f$.

There is a further issue with asserting elementarity \emph{inside}
$N_{m+3}$. A formula code there need not be a numeral from the
surrounding arithmetic. The sets $\omega$ and $A^{<\omega}$ are
already present in $N_{m+2}$, and their definitions give the same
sets in the next structure by elementary inclusion. Transitivity
therefore puts every relevant code $b$ and assignment $v$ in
$N_{m+2}$. All natural numbers and all indices are fixed by $h$,
since they belong to $Y_0$. Hence $h(v)=f\circ v$. Transfer the
single formula for set satisfaction from $N_{m+2}$ once along
inclusion and once along $h$. In $N_{m+3}$ we obtain
\[
        \satset(A,b,v)\ \longleftrightarrow\
                        \satset(A',b,f\circ v).
\]
This proves internal elementarity for the full range of assignments.

The least moved ordinal is $\kappa_0$. In the last structure start
from the empty graph and successively append
$\pair{i,\kappa_i}$ for $0\le i\le m$ using pairing and union.
Induction in the surrounding arithmetic shows that the internal
value of $\num i$ has exactly the preceding numeral values as
members, so no internal index of the required sequence is missed.
We have proved $E(\num m)$ there. Reflect this sentence by inclusion
to $N_0$. The number of levels used depends on $m$. We have verified
in $\PA$ every axiom code of $\TE$ in $N_0$, one order at a time.
Induction on proof lines now gives soundness for any supplied proof.
Logical axioms use substitution and the truth equations, generalization
uses all updates of an assignment, and modus ponens preserves truth.

\begin{proof}[Proof of Theorem~\ref{finite:witness}]
It remains to identify the arithmetic just interpreted. The members
of $\beta(n)$ are exactly the smaller bottom numbers. Apply strong
induction from Lemma~\ref{arith} to the relativized formula $W$.
Every bottom label satisfies $W$. Their classes are distinct since
strict inequality gives membership and foundation forbids
self-membership. Zero and successor give the empty set and set
successor.

There is an exact row of all bottom labels in $B_0$. Apply $h$ to
the assertion that such a row exists in $B_0$. The resulting
assertion in $B_1$ is witnessed by comprehension at $c_0$, since
the bottom cell is fixed. Reflect back. The class of the row is
inductive, and every inductive set contains all these classes by
the same induction with parameters. Thus they give exactly
$\omega^{N_0}$. Membership gives the numerical order. Induction
on the second argument identifies addition, multiplication and
exponentiation from their initial values and recursion equations.
By induction on syntax, the interpreted bounded matrix agrees with
$B_\theta$.

Apply the conclusion of the supplied proof in $N_0$ to the
number represented by the reserved name $u$. The block equations
supply a list of bottom witness names. For each $a_i$ name zero
and $a_i$ successive successors. External induction identifies
the final name with the internal numeral. Hence the positive
$B_\theta$ test is selected on these names, $u$ and the witnesses,
omitting unused entries according to the free-variable list.
Realize this test together with all the successor facts, zero, all
witness names and, where needed, numerical equalities to the chosen
representatives. In this single failing trial the parameter values
are exactly $\vec a$, the input is its own offending $x$, and
every witness has value below $s$. This contradicts \eqref{bad}
and finishes the proof in $\PA$.
\end{proof}
\section{Intervals and insertion of low bits}\label{sec:scale}

To obtain a trial at an economical level we need an action which
multiplies a whole interval of indices by the same factor. The next
two sections prove the required part of the scaling phenomenon of
\cite[Theorem 7.2]{dougherty2} directly in $\PA$. The first step
is to understand how a short row changes when space is made for
additional low bits.

Here the table level is $l$. Write $\pi(a)$ for the period of row
$a$, and abbreviate $J_a(i)$ to $a(i)$, reserving $a*i$ for a
table entry. Residues in comparisons of row indices use the order
$1,\ldots,2^l$, with zero last, unless explicitly taken as ordinary
remainders. Bit positions start at zero. If $a(i)=j<l$, bit $j$
of $a$ is zero. In fact at level $j+1$ the output is $2^j$, so
the row index there is zero or strictly less than $2^j$.
In particular $a(0)=v_l(a+1)$ is the first zero bit, defaulting
to $l$. We write $w:\alpha\mapsto\beta\mapsto\gamma$ when $w$
has critical point $\alpha$ and its next two orbit points are
$\beta,\gamma$. By \eqref{acteq} applying $J$ to these three
points gives the corresponding triple for $J\bat w$ whenever the
images are unsaturated. We use row indices in this notation as well.

\begin{lemma}[Translations]\label{shift}
Let $d$ be a power of two, $d\mid t$, and $0<t\le l$.
If $2^t\nmid a$, then
\[
                    a(t)\ge\min(l,t+d).
\]
If also $l>t+d$ and the ordinary remainder of $a$ modulo $2^{t+d}$
is at least $2^t$, then $a(t)>t+d$. Moreover
\[
                  J_{2^t-1}(i)=t+i
             \qquad(0\le i\le d,\quad t+i<l).
\]
\end{lemma}
\begin{proof}
Induct on the positive integer $t$, proving the bounds before the
translation formula. It suffices to use the largest power of two
$d$ dividing $t$. The weak bound for this $d$ gives even the
strict bound needed for every smaller one when $l$ exceeds the
smaller endpoint. Lift the row index to a higher level and project
back if necessary, so we may prove the bounds at $l>t+d$.

If $t>d$ and $2^{t-d}\nmid a$, then $2d\mid t-d$ and the earlier
bound gives $a(t-d)\ge t+d$. Growth up to saturation proves both
claims. Otherwise $a$ fixes all positions below $t-d$.

We describe a partition of $[t-d,t-1]$ into intervals with shared
endpoints $[\alpha,\beta]$, each having a row
$w:\alpha\mapsto\beta\mapsto t$. There is no interval to construct
when $d=1$. For $d>1$ first work on $[0,d-1]$. Use $[0,d/2]$
and then the intervals
\[
               [d-2b,d-b]\qquad(b=d/4,d/8,\ldots,1)
\]
with the list empty if $d=2$. The initial triple comes from the
translation by $d/2$. For the others transport
$0\mapsto b\mapsto 2b$ by the translation by $d-2b$, available
through $2b$ since $2b\mid d-2b$. If $t>d$, transport the entire
list by the translation by $t-d$, available through $d$.
Only smaller positive translation parameters have been used.

Descend on the nonzero remainder of $a$ modulo $2^t$. If
$a(t-d)\ge t$, increase up to saturation gives $a(t)\ge t+d$.
Equality forces the consecutive images to fill $[t,t+d]$, so all
these bits of $a$ are zero, excluding the hypothesis of the strict
bound. In the other case $a(t-d)<t$ while $a(t-1)\ge t$, since
the nonzero row at level $t$ has period at most $2^{t-1}$. This
also handles the initial case $t=d=1$, when the other case cannot
occur. Choose an interval in the partition with
$a(\alpha)<t\le a(\beta)$. The row $a*w$ has valuation
$a(\alpha)\in[t-d,t)$, using fixation below $t-d$. Its projection
at level $t$ is a nonzero output and hence strictly larger than
the projection of $a$. The output at level $t+d$ is likewise nonzero
and strictly larger, so the extra hypothesis for the strict bound
is preserved. Use the descending hypothesis and
\[
              a(t)=J_{a*w}(a(\beta))\ge J_{a*w}(t)
\]
to finish both bounds.

For the translation work at level $t+d+1$ and put $D=2^t$.
For $K=Dj$ with $0<j<2^d$ and $0<i<D$, the strict bound just
proved gives $\pi(K+i)\mid D$. Starting with $K*1=K+1$, use
$(K+i)*(K+1)=(K+i)*1$ to obtain $K*i=K+i$ up to $i=D$.
Starting now with $(D-1)*1=D$, the recursion gives
$(D-1)*j=Dj$ through $j=2^d$. Evaluate at $j=2^i$ and project
or lift to the specified level. This completes the simultaneous
induction.
\end{proof}

\subsection{The insertion formula}

Suppose an index ends in $t$ ones. Its outputs are multiples of
$D=2^t$, by projection to level $t$. The formula below replaces each
output by a block of $D$ successive entries ending at that output.
For example, at level four take $t=1$, $K=12$ and $a=13$. The
period block $14,0$ of $a$ expands to $13,14,15,0$ for $K$.
The delicate point is the passage from the end of one block to the
beginning of the next.

\begin{lemma}[Low-bit insertion]\label{insert}
Let $N$ be a power of two dividing $t$, where $0\le t\le l$.
Put $D=2^t$, let $D\mid K$, and suppose $a=K+D-1$ has period
$r\le 2^N$. Then
\begin{equation}\label{insert:eq}
 K*(Dw+j)=F(Dw+j):=a*(w+1)-D+j
       \qquad(0\le w<r,\quad 1\le j\le D).
\end{equation}
In particular $K*D=K+D$ and $\pi(K)=Dr$.
\end{lemma}
\begin{proof}
All additions to indices are cyclic. When $t=0$, $a=K$ and the
formula is the definition. When $K=0$ and $t>0$, we must have
$l\le t+N$, since otherwise Lemma~\ref{shift} gives
$J_{D-1}(N)<l$, contrary to $r\le2^N$. Projecting the last
calculation of that lemma gives $(D-1)*j=Dj$ through
$j=2^{l-t}$, as required for the identity row.

Induct on the level, and at the same level descend on nonzero
multiples $K$ of $D$. Now $D>1$, $t<l$ and $H=2^{l-1}$ is
divisible by $D$. The $r$ distinct outputs of $a$ are multiples of
$D$ and increase up to the final zero. Thus $Dr\le2^l$.
The proposed $F$ is a strictly order-preserving injection from
the table of size $Dr$ into the given table, with $F(0)=0$,
$F(1)=K+1$. Extend it periodically in its argument.

\emph{Projection.}
The period $r_-$ of the projection of $a$ at level $l-1$ divides
$r$. Reducing the proposed block formula modulo $H$ gives exactly
the lower formula repeated with period $Dr_-$. The lower-level
induction therefore yields
\begin{equation}\label{insert:proj}
                 F(j)\equiv K*j\pmod H\qquad\text{for all }j .
\end{equation}
In particular this gives $K*D\equiv K+D\pmod H$. We have yet to
prove equality at the current level.

\emph{A simultaneous descent.}
For $i=Dr-1,\ldots,1$ prove that $F$ preserves the entire $i$th
row, assuming this for larger rows and for zero. It suffices to prove
\begin{equation}\label{ins:succ}
                         F(i)*(K+1)=F(i+1).
\end{equation}
Indeed $\pi(F(i))\mid H$ since $F(i)$ is nonzero. Equation
\eqref{insert:proj} and the homomorphism property of left translations
then give
\[
\begin{aligned}
 F(i)*F(j)&=F(i)*(K*j)=F(i+1)^{[j]}\\
           &=F((i+1)^{[j]})=F(i*j).
\end{aligned}
\]
The products inside $F$ are in the table of size $Dr$. The powers
of $i+1$ only use larger rows or zero, so the penultimate equality
uses only the descending hypothesis.

If $D\nmid i$, we have $F(i+1)=F(i)+1$. The already preserved
larger rows and zero send the entire power sequence of $i+1$ to
that of $F(i)+1$. Injectivity and preservation of zero show that
the two sequences first hit zero at the same time. Thus
$\pi(F(i))=\pi(i)$, with the latter computed in the small table.
Its level is $t+\log_2 r\le t+N$, so Lemma~\ref{shift} gives
$\pi(i)\mid D$. Consequently $F(i)*(K+1)=F(i)*1$, proving
\eqref{ins:succ} within a block.

\emph{The carry.}
Let $i=Dw$, where $1\le w<r$. Set
\[
             C=F(i)=a*w,\qquad K'=C*(K+1)-1 .
\]
The output $C$ is nonzero and exceeds $K$. Modulo $D$ its row
is the identity, so $C*(K+1)$ is congruent to $1$ and is nonzero.
It follows that $D\mid K'$ and $K'\ge C>K$.
The lower-level congruence and the recursion imply
\[
 F(i+1)\equiv K*(i+1)\equiv C*(K+1)=K'+1\pmod H .
\]
Using the proposed formula for $F(i+1)$ gives
$K'+D\equiv a*(w+1)\pmod H$.

We check the period hypothesis for the larger multiple $K'$.
The element $a*(w+1)$ generates a proper subalgebra of the
$r$-element image of left translation by $a$. It is zero or larger
than $a+1$, so its powers never reach $a+1$. By Lemma~\ref{table}
the subalgebra size is a power of two and hence at most $r/2$.
Projection cannot increase this size. Lifting the resulting generator
to $K'+D$ can at most double it, by applying the period assertion
to its predecessor row. Thus $\pi(K'+D-1)\le r$.

Apply the descending hypothesis at $K'$ and use the composite
left translation with index $K'$. We obtain
\[
 K'+D=K'*D=C*(K*D)=C*(K+D)=a*(w+1).
\]
The third equality uses only \eqref{insert:proj} and $\pi(C)\mid H$.
The last is \eqref{tbl:row} for $a$. This proves \eqref{ins:succ}
also at a carry. The descent is complete. Since $F$ is a homomorphism
and takes $1$ to $K+1$, it agrees everywhere with the row of $K$.
The first return is at $Dr$.
\end{proof}

\begin{cor}\label{secondbit}
The position $a(1)$ is the second zero bit of $a$, or $l$ if
there are fewer than two. More generally, for a power of two $N$
with $N\mid t$, $t+N\le l$, $2^t\mid K$, put $a=K+2^t-1$ and
$u=a(N)$. Then
\begin{equation}\label{add}
 u\ge t+N,\qquad J_K(t+N)\ge u,\qquad
 K*2^t\equiv K+2^t\pmod{2^u}.
\end{equation}
\end{cor}
\begin{proof}
If the first two zero bits are $h<q$, project to level $q+1$.
There $K=a+1=2^q-2^h$ and $K+2^h-1=2^q-1$ has period two.
Indeed its first output is $2^q$ and the next is zero by projection
and strict increase. Apply Lemma~\ref{insert} with $N=1,t=h$.
It gives $\pi(K)=2^{h+1}$, so $a*2=K*K\ne0$. Thus $a(1)\le q$.
It exceeds the first zero bit and must itself be a zero bit, proving
the assertion, including the case of too few such bits.

For \eqref{add}, $a(0)\ge t$ and growth gives $u\ge t+N$.
At level $u$ the period of $a$ divides $2^N$. Lemma~\ref{insert}
gives $\pi(K)\mid2^{t+N}$ there and the asserted entry in column
$2^t$. Reading these statements at the original level proves the
claim.
\end{proof}
\section{Square scaling}\label{sec:square}

The insertion lemma controls a carry. We now arrange the carries
so that a whole block of $N$ bit positions in an input is stretched
to $N^2$ positions in the output.

\begin{lemma}\label{scale}
For $N=2^{2^m}$ and $l>N^2$ we have
\[
                       J_{2^N-2}(i)=Ni\qquad(0\le i\le N).
\]
\end{lemma}
\begin{proof}
It suffices to work at $l=N^2+1$, since all asserted valuations
are below that level. In the induction on $m$ maintain also the
availability of rows with triples
\begin{equation}\label{triples}
 N/2^{2^{j+1}}\ \longmapsto\ N/2^{2^j}\ \longmapsto\ N
                         \qquad(0\le j<m).
\end{equation}
The list is empty for $m=0$. We first derive the scaling at a given
stage from these triples, then produce those for the next stage.

\emph{A bound for rows with a specified block.}
Suppose $N\mid t$, $t+N\le l$, and
\[
       a\bmod 2^{t+N}=2^t x+2^t-1,\qquad 1\le x\le 2^N-2 .
\]
We prove by descending induction on $x$ that
\begin{equation}\label{scale:bound}
            a(N)\ge\min(l,t+N^2).
\end{equation}
We also prove that $a(N)=l$ if $t=0$ and
$a\bmod 2^{N^2}>2^N$. We may assume throughout a step that
$a(N)<l$.

For $x=2^N-2$ the first two zero bits give $a(0)=t$ and
$a(1)\ge t+N$. For $0\le i<N$ let $c_i=a*(2^i-1)$.
The translation by $i$ on positions zero and one, using the identity
for $i=0$, and \eqref{acteq} show that $J_{c_i}$ takes
$a(0),a(1)$ to $a(i),a(i+1)$. Its unsaturated action is strictly
increasing, so each of these gaps is at least $N$. This proves
\eqref{scale:bound} in the initial case.

If $t=0$ and $a(N)=N^2$, all the gaps are exactly $N$. Each
$J_{c_i}$ maps $[0,N]$ onto $[iN,(i+1)N]$. For $1\le i<N$
the number $c_i$ is odd by reduction modulo two. For any $j$
in this image interval, bit $j$ of $c_i$ is zero and its projection
at level $j+1$ is nonzero. That projection is an output of row
$a$, so the projected index of $a$ is zero or strictly smaller.
Thus bit $j$ of $a$ is also zero. The intervals cover all positions
from $N$ through $N^2-1$, excluding the extra hypothesis. This
proves the strengthened initial case.

Now let $x<2^N-2$. We need a triple
$w:\alpha\mapsto\beta\mapsto N$ satisfying
\begin{equation}\label{crossing}
                t<a(\alpha)<t+N\le a(\beta).
\end{equation}
If $a(1)\ge t+N$, the given block has exactly one zero bit,
by Corollary~\ref{secondbit}. This bit cannot be the first position
of the block, since that would give the excluded largest $x$.
Thus $t<a(0)<t+N$. The row $2^N-3$ has critical point zero, first
zero bit one and second zero bit $N$, giving the triple needed.
If $a(1)<t+N$, then $a(1)>t$ and $a(N-1)\ge t+N$, since the
low $t+N$ bits contain fewer than $N$ zeros. The intervals with
first two endpoints in \eqref{triples} partition $[1,N/2]$
in reverse index order. The intervals $[N-2b,N-b]$ from the proof
of Lemma~\ref{shift} cover $[N/2,N-1]$. For $N=2$ the latter
case cannot occur. Otherwise an interval crossing $t+N$ gives
\eqref{crossing}.

Put $K=a*w$. By \eqref{acteq}, $v_l(K)=a(\alpha)$ lies strictly
between $t$ and $t+N$. Thus $K\bmod 2^{t+N}=2^t x'$ with $x'$
positive and even. It is a nonzero output at that level, so
$x'>x$ and $x'\le 2^N-2$. Apply the descending hypothesis to
$a'=K+2^t-1$. When $t=0$ the extra hypothesis is inherited as
well, since the projection of $K$ at level $N^2$ is a nonzero
output there. Corollary~\ref{secondbit} now gives
\[
            a(N)=J_K(a(\beta))\ge J_K(t+N)\ge a'(N).
\]
This finishes the descent.

\emph{Repeating bits.}
Let $Y=2^N-1$ and let $F(z)$ repeat each of the low $N$ bits
of $z$ exactly $N$ times. For $1\le z<Y$ put $t=Nv_N(z+1)$.
The trailing ones in $z$ give
\[
 F(z)=C+2^t-1,\qquad F(z+1)=C+2^tY,\qquad 2^{t+N}\mid C .
\]
We claim $F(z)*u=C+2^t u$ for $1\le u\le Y$. For $u=1$ this
is the first-column rule. In passing to $u\ge2$ the preceding
value is $K=C+2^t(u-1)$. Apply the bound to $a'=K+2^t-1$ with
$x=u-1$. If $t>0$, then $t\ge N$, so $a'(N)=l$. If $t=0$,
then $C=F(z)>0$ is a multiple of $2^N$ with the lowest block
zero, so $2^N<C+u-1<2^{N^2}$. The strengthened bound gives the
same conclusion. By \eqref{add} the period of $K$ divides
$2^{t+N}$ and $K*2^t=K+2^t$. As $2^{t+N}\mid C$, the recursion
therefore gives
\[
                   K*(C+2^t)=K*2^t=K+2^t .
\]

Finally $(Y-1)*1=Y=F(1)$. Taking $u=Y$ in the claim and applying
\eqref{tbl:row} successively gives $(Y-1)*z=F(z)$ through $z=Y$.
The inputs $z=2^i$ give the required valuations for $i<N$.
For the endpoint use $J_Y(0)=N$, $J_{Y-1}(0)=0$ and
$(Y-1)*Y=2^{N^2}-1$ in \eqref{acteq}. They give
$J_{Y-1}(N)=J_{2^{N^2}-1}(0)=N^2$.

For the next scale $N^2$ lift the rows to the required higher
level. The unsaturated triple values and the just proved scaling
persist there. Transport all the old triples by the scaling action.
This multiplies their entries by $N$. The one missing triple is
$1\mapsto N\mapsto N^2$, given by the scaling row itself since
$v_l(2^N-2)=1$. This includes the transition from the initial
empty list and completes the induction.
\end{proof}
\section{A whole trial below one period threshold}\label{sec:size}

We now assume $\LT$ and work in $\PA+\LT$. For a fixed trial
length we first make a short synchronized chain. To make many
numbers available at its start we will insert edges \emph{before}
this chain. Each insertion moves the last coordinate higher. The
scaling lemma lets us reserve enough positions for exponentially
many insertions while keeping the whole trial below the single threshold $q(k)$.

\begin{prop}\label{small}
Given $\ell\ge1$ and $H\ge\max(6,\ell)$, for all sufficiently
large $k$ there is a trial of length $\ell$ and height $H$ at a
level $s\le q(k)-1$ admitting every $x\le k$.
\end{prop}
\begin{proof}
The parameters controlling the fixed part of the construction are
\[
\begin{aligned}
 u_0&=H+1,& u_j&=\sum_{i<j}u_i-1\quad(1\le j\le H),\\
 \delta&=\sum_{j=0}^H u_j=1+H2^H,& f&=2+\ell,\qquad r=H+f\delta .
\end{aligned}
\]
Indeed each partial sum is twice the preceding sum minus one.
Let $\lambda_i=j_*^i(0)$, $b=\lambda_{r+\delta}$.
Choose a scale $N=2^{2^m}\ge\max(4,b)$ and work at
\begin{equation}\label{working}
                         s=j_*(Nb)+1=q(Nb+1).
\end{equation}
Until the insertion of edges we allow all rows.

\emph{A rescaled orbit.}
Write $J=J_1$. Its orbit starts $0\mapsto1\mapsto2$ by direct
calculation in $A_3$ and projection. For $0\le i<Nb$ put
\[
              Y_i=J\bat J_{2^i-1},\qquad U_i=Y_i\bat J.
\]
Here $Y_0$ is the identity. The row $Y_i$ fixes zero, and
$Y_iJ=JJ_{2^i-1}$. Lemma~\ref{shift} through position one gives
$Y_i(1)=j_*(i)$ and $Y_i(2)=j_*(i+1)$. Thus
\[
                  U_i:0\longmapsto j_*(i)\longmapsto j_*(i+1).
\]
These points are unsaturated by \eqref{working}. Between the two
inputs $0$ and $j_*(i)$ strict increase gives
$j_*(i+1)\ge2j_*(i)$. In particular $s>N^2$.

Set $V=J\bat J_{2^N-2}$ and $K=V\bat J$. Since $c_V=J(1)=2$,
$V$ fixes zero and one. By $KV=VJ$ and Lemma~\ref{scale},
\[
 \alpha_0=0,\qquad
 \alpha_i=K^i(0)=V\lambda_i=j_*(N\lambda_{i-1})
                           \quad(1\le i\le r+\delta+1).
\]
Indeed $\lambda_{i-1}\le b\le N$, so scaling applies there and
the subsequent action of $J$ has input at most $Nb$. In particular
$\alpha_1=1$, $\alpha_2=j_*(N)$ and
$\alpha_{r+\delta+1}=s-1$. The critical point of $K$ is zero.

\emph{Synchronization.}
Take $B=(\alpha_0,\ldots,\alpha_H)$ and put
\[
 R_j=K^j\bat K,\qquad L=R_0^{u_0}\cdots R_H^{u_H},\qquad
 L_j=R_0^{u_0}\cdots R_{j-1}^{u_{j-1}}.
\]
Powers in these expressions are compositions. Each $R_j$ fixes
everything below $\alpha_j$ and advances $\alpha_i$ one place
for $j\le i\le r+\delta$, by \eqref{acteq}. The factors of
higher index act first, so $(LB)_i$ has orbit index
$i+\sum_{a\le i}u_a$. In particular $(LB)_0=\alpha_{H+1}>B_H$.
For $1\le j\le H$ we have
\[
\begin{aligned}
 (LB)_i&=L_jB_i\quad(i<j),\\
 (LB)_{j-1}&=\alpha_{j+u_j}=R_j^{u_j}B_j,\qquad
 L_j(LB)_{j-1}=(LB)_j .
\end{aligned}
\]
The middle equality is precisely the recursion for $u_j$.
Hence $L_j$ witnesses the $j$th position of $B\to LB$.
Repeated transport by $L$ gives
$C_0\to\cdots\to C_f$ with $C_j=L^jB$. Each application advances
the top by $\delta$, so the final top is $\alpha_r$. Put $P=L$,
which fixes everything below $(C_0)_0$.

Tentatively take $\cc=(B_0,(B_1,\ldots,B_6))$ and $\ddc=P\cc$.
These tuples need not yet be positive cells over the base.
The shifted product
\[
                 Q=R_1^{u_0-1}R_2^{u_1}\cdots R_6^{u_5}
\]
fixes everything below $B_1$ and satisfies
$QB_{i+1}=(LB)_i$ for $0\le i\le5$. Indeed the displacement is
$\sum_{a\le i}u_a-1$. If $e=\sum_{a\le5}u_a$, then
$Q(LB)_5$ has orbit index $4+2e$, while $(LB)_6$ has index
$6+e+u_6=5+2e$. Thus $Q$ verifies the eligibility equations
for $\cc$ at $C_1$ and $P\bat Q$ verifies them for $\ddc$ at
$C_2$. Only the location above the base and the restrictions on
the acting rows remain to be arranged.

\emph{Doubling entire rows.}
To insert an edge it will suffice to have a row $A$ satisfying
$AB=LB$ and advancing the current last point without saturation.
We will preserve this equality for a list of rows while doubling
the length of that list. Put
\[
                         X=K^r(K\bat K^{\delta-1}).
\]
The factor in parentheses fixes zero and takes $Kz$ to $K^\delta z$.
Applying it to $0,1=K0,\alpha_2=K1$ gives, after the remaining
factor,
\[
 X0=\alpha_r,\qquad X1=\alpha_{r+\delta}=L\alpha_r,\qquad
 X\alpha_2=\alpha_{r+\delta+1}=s-1 .
\]
Transport $U_i$ for $0\le i<N$ by $X$. The resulting rows satisfy
\[
 w_i:\alpha_r\mapsto v_i\mapsto v_{i+1},\qquad
 v_i=Xj_*(i),\quad v_0=L\alpha_r,\quad v_N=s-1 .
\]
The last equality ensures that none of the earlier values saturates.

Starting with the one row $L$, construct a list of length $D=2^N$
with
\begin{equation}\label{line}
 \alpha_r=t_0<\cdots<t_D=s-1,\qquad
              A_jB=LB,\quad A_jt_j=t_{j+1}\quad(j<D).
\end{equation}
The initial list reaches $v_0$. If the current list reaches $v_i$,
replace every row in a copy of it by $w_i\bat A_j$ and every point
by its $w_i$ image. By \eqref{acteq} this copy starts at $v_i$
and ends at $v_{i+1}$. All its points remain strictly increasing.
Both $B$ and $LB$ are fixed pointwise by $w_i$, since their tops
are below $\alpha_r$. Thus every new row still sends $B$ to $LB$.
Append the copy. Each of the $N$ steps doubles the length, proving
\eqref{line}. This is a use of the doubling argument of
\cite[Lemmas 3--5]{dougherty1} in which the entire action on $B$
is retained.

\emph{Prepending edges.}
At step $j$ the full chain starts at $B$ and has last coordinate
$t_j$. Apply $A_j$ to it and prepend $B\to A_jB=LB$. The new
top is $t_{j+1}<s$. Carry along the images of $C_i,\cc,\ddc$,
and replace $P,Q$ and all edge witnesses by their images under
$A_j\bat(\,\cdot\,)$. Equations \eqref{acteq}--\eqref{fixeq}
preserve synchronization, the fixed initial intervals and the
eligibility equations. In particular the original synchronized part
is never required to start at the new base.

Use the same letters for the transported data after all $D$ steps.
There are now $D$ edges before $C_0$. Deleting the top coordinate
of each column gives $e(D)\le(C_0)_{H-1}$. The first coordinates
of $C_0$ and $C_1$ are above $B_H$, and the first seven entries
of each give genuine positive cells $\cc<\ddc=P\cc$ at $C_2$.
The row $P$ fixes everything below $(C_0)_0=p_{\cc}$, so it
belongs to $\act$. The eligibility witnesses also belong to
$\act$ by their fixed initial intervals. Eligibility of $\cc$ at
$C_1$ passes to $C_2$, while $\ddc$ is eligible there directly.
All columns after the base are available by transitivity.
Thus $T^i=C_{2+i}$ for $0\le i\le\ell$ is a trial, and it admits
every $x\le D$.

\emph{Choosing the scale.}
Let $N_0$ be the first allowed scale at least $\max(16,b)$.
For $k\ge bN_0+2$ take the largest scale $N$ with $bN\le k-2$.
The next scale is $N^2$, so
\[
          k-2<bN^2,\qquad k\le bN^2+2\le 2N^3\le2^N .
\]
The last inequality holds at $16$ and persists by induction.
As $q$ increases strictly, \eqref{working} gives
\[
                      s=q(Nb+1)\le q(k-1)\le q(k)-1 .
\]
Hence the same trial covers the whole interval, including its
endpoint.
\end{proof}

\begin{cor}\label{prop:lower}
$\PA+\LT$ proves $\RFN^{\rm arith}_{\Sigma^0_1}(\TE)$ and, for
all the data of Theorem~\ref{finite:witness}, proves
\[
 \exists k_0\ge1\ \forall k\ge k_0\ \forall x\le k\
       \exists\vec y<q(k)-1\quad\Tr_{\rm bd}(\theta,\vec a,x,\vec y).
\]
An internally finite batch of proofs can use a common trial.
\end{cor}
\begin{proof}
Take the length of Theorem~\ref{finite:witness}, set
$H=\max(6,\ell)$ and apply Proposition~\ref{small}. For reflection,
prefix the existential sentence by a vacuous universal quantifier
and take $x=k=k_0$. The generalization and restriction to $\omega$
are verified syntactically in $\PA$.

For a batch, collect the lengths and take their maximum together
with $1$. Cutting a trial back to a smaller positive length preserves
its admitted inputs. In fact the construction works for $x\le2^N$
with components below $q(Nb+1)$. Induction on the batch length and
on the input interval collects the witnesses into a table. There
is no corresponding estimate for the code of the table itself.
One may also enlarge $b$, for example to
$\lambda_{H+(4+2\ell)\delta+2}$. Then the last point in
\eqref{line} is $\alpha_{r+\delta+1}\le s-1$, which suffices for
every transport.
\end{proof}
\section{From a proof with a cofinal orbit to a finite list of ranks}
\label{sec:transfer}

The following comparison will let us apply the finite witness
theorem to the Wholeness Axiom. Write $W^{\cof}$ and
$W^{+,\cof}$ for the extensions of $W^-$ and $W^+$ by the
following cofinality assertion \cite{jeon,jm}. For every ordinal
$\alpha$ there exist $n\in\omega$ and a sequence of ordinals
$f$ of domain $n+1$ such that $f(0)$ is the least moved ordinal,
$f(i+1)=j(f(i))$ for $i<n$, and $f(n)>\alpha$.
This asserts the existence of a finite orbit long enough to pass
a given ordinal. We do not include a separate assertion of existence
for every internally specified length.

\begin{theorem}\label{thm:transfer}
$\PA$ proves the universal closure over arithmetic sentence codes $a$ of
\[
 \prov_{\TE}(\widehat a)\ \longleftrightarrow\
 \prov_{W^-}(\widehat a)\ \longleftrightarrow\
 \prov_{W^{\cof}}(\widehat a).
\]
The same holds with choice added throughout.
\end{theorem}

Lemma~\ref{upper:translate} and inclusion give two implications.
For the remaining one we turn a proof into a tree whose height
bounds the number of changes of rank that can occur while following
a branch. We give details of this cut elimination \cite{gentzen} so that the argument
applies to internal proof codes.

\subsection{A finite elimination of cuts}

A refutation starts with a list of formulas in negation normal form.
Retain the list at each step. A conjunction adds both constituents,
a disjunction branches by adding one constituent on each side, an
existential adds an instance with a fresh variable, and a universal
adds an instance with an admissible term. A leaf contains complementary
literals. Treat equality as a relation, adjoining universal axioms
for equivalence and congruence of all symbols. Substitution for
general terms and formulas then follows by induction on syntax.

\begin{lemma}\label{cut}
$\PA$ verifies that from a proof of a closed formula one can obtain
such a refutation of the closed axioms used together with the
negation of the conclusion.
\end{lemma}
\begin{proof}
Temporarily allow a cut, branching by adding a formula or its
dual. A list containing dual formulas closes by induction on their
construction. At a quantifier first introduce a fresh variable
from the existential and use that variable in the universal.
The negations of the propositional axioms close by decomposing the
connectives down to complementary substituted formulas.
Universal instantiation uses the same term on both sides.
For the distribution axiom introduce a fresh witness to the
failure of the universal conclusion and instantiate the universal
premise there. The side condition leaves the antecedent unchanged.
Modus ponens is simulated by cutting in the two premises, and
generalization by a fresh variable in the negated conclusion.
The line induction admits open intermediate conclusions. Rename the
generalized variable in the earlier tree to the fresh one, which
leaves the closed theory assumptions unchanged.
Thus a refutation with cuts is built by induction on proof lines.

The rank of a cut counts connectives and quantifiers. Consider
one cut whose two subtrees have only lower cuts. We combine them
using only lower cuts by induction on the sum of their heights.
Weakening and substitution of a term for a free variable preserve
height and the cut-rank bound after freshening eigenvariables.
If one side of the cut is already in the common context, use the
subtree with that side. A closed leaf either closes in the context
or has the dual of the cut literal in the context, which is the
same case.

If a first rule in a subtree does not decompose the cut formula
on that side, combine the opposite subtree with each child by the
height induction and reapply the rule. This includes a lower cut.
If both first rules decompose their cut formulas, first combine
each child with the original opposite tree by the same height
induction. This removes the retained copy of the cut formula in
each child. For a conjunction $B\land C$ we now have three trees
with additions $B,C$ together, the dual of $B$ alone, and the
dual of $C$ alone. Two smaller cuts suffice. For a quantifier first rename the existential eigenvariable away
from the whole opposite subtree and its instantiating term. Substitute
that term for the eigenvariable and cut once on the instance.
The dual cases interchange the sides. This proves the reduction.

Induct on tree height to remove all cuts of maximal rank, and
then on the rank bound. The inductions concern existence of finite
coded output trees, for which full induction in $\PA$ suffices.
\end{proof}

\subsection{A truth test indexed by the depth of the tree}

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
Apply Lemma~\ref{cut} to a proof of $\widehat a$ in the cofinal
theory. Let $h$ be the height in edges of the resulting tree and
$d\ge1$ bound the nesting depth of $j$ in every term of the tree.
In $\ZF$ take a witness to $E((h+1)d)$, including the extra image
point of Lemma~\ref{upper:layers}, and put
\[
                   A_i=V_{u_{1+id}}\qquad(0\le i\le h+1).
\]
These ranks satisfy $\ZF$ and form an elementary chain. With choice
their well-ordering witnesses also belong to the ranks by the
finite extra rank of the graphs. Interpret $j$ in $V_\mu$ by
extending $e$ arbitrarily to a total function, say with default
value $\varnothing$. For arguments in $A_i$, $i\le h$, each
term in the tree has value in $A_{i+1}$. Each application of $j$
in it is within the original domain.

For arbitrary assignments in this expanded structure define tests
$L_i$ by syntax recursion. Let $L_{h+1}$ always hold. For $i\le h$
use actual truth for literals and the usual rules for conjunction
and disjunction, with
\[
\begin{aligned}
 L_i(\exists x\,B)&\ \longleftrightarrow\
                  \exists x\in A_{i+1}\ L_{i+1}(B),\\
 L_i(\forall x\,B)&\ \longleftrightarrow\
          \forall k\in[i,h]\ \forall x\in A_k\ L_k(B).
\end{aligned}
\]
Assignments on the right are updated at $x$. Induction on formulas
gives the substitution law for term values. It also gives
$L_i\Rightarrow L_{i+1}$. Existential witnesses remain available,
whereas a universal has fewer stages left to check.

If all formulas at the root pass at stage zero, start with any
assignment there in $A_0$. At a node of depth $i<h$ whose list
passes at stage $i$ with parameters in $A_i$, select a child
passing at stage $i+1$. For a disjunction take a true branch.
For an existential assign the new variable its witness. For a
universal use $k=i+1$ and the value of the instantiating term.
Any extra free variables in the term can be assigned the empty
set. The retained list passes by monotonicity. A leaf at depth
at most $h$ cannot pass because its complementary literals are
evaluated literally. We check that all root axioms pass.

\emph{Pure formulas.}
For parameters in $A_{i+1}$, truth of a pure formula there implies
$L_i$. This follows by induction. At an existential keep its witness
and use elementary inclusion into $A_{i+2}$ when another stage
is needed. For a universal, for each $k\ge i$ use elementary
inclusion into $A_{k+1}$ and instantiate at any element of $A_k$.
The terminal stage is automatic. In particular pure axioms pass.
In an elementarity axiom, after the universal parameters have been
assigned at some stage $i$, they are all in $A_i$. The formula on
these parameters there agrees with the same formula on their
images in $V_{u_{2+id}}$ by restriction of $e$. Both can be read
in $A_{i+1}$ by elementary inclusion. Treating the image terms
as values, the pure-formula assertion applies to the needed
polarities of the two formulas in the biconditional.

\emph{Bounded formulas with $j$.}
For parameters in $A_i$, truth in the expanded structure implies
$L_i$ for a bounded formula. A witness belonging to the value of
a bounding term lies in $A_{i+1}$ by transitivity. For a bounded
universal at a later stage $k$, an argument in $A_k$ either
satisfies the outside-bound literal or is a genuine instance, to
which the induction hypothesis at $k$ applies. This also permits
a leading block of unrestricted universal quantifiers when the
bounded instances are true for every allowed assignment.
For separation on $a_0\in A_i$ take the subset specified by actual
satisfaction in the expanded set structure. It is in $A_i$ by its
rank, hence is an available existential witness. The membership
biconditional passes at every required later assignment by the
bounded assertion. No collection of images for arbitrary formulas
involving $j$ was used.

\emph{The remaining axioms.}
Actual equality gives congruence, and $u_0$ witnesses nontriviality.
For cofinality at $\alpha\in A_i$ an ordinal, use the least moved
ordinal $u_0$ and the witnesses
\[
                   n=1+id,\qquad f=u\upharpoonright(n+1).
\]
Since $1+id\le(h+1)d$, even the last required sequence is available.
These witnesses belong to $A_{i+1}$ and $f(n)=u_{1+id}>\alpha$. The test
for the first moved ordinal is bounded, as are the recursion and
last-value tests on the sequence. One can name $\omega$ by an
existential variable specified by its pure definition. All these
witnesses remain available as the existential block is traversed,
and reaching stage $h+1$ already suffices.

It follows that the negation of $\widehat a$ cannot be true in
$A_1$. Its arithmetic, including every finite assignment, is the
ambient arithmetic. Thus we have $\Sat(\mathcal N,a)$, where
$\mathcal N$ is the natural number structure. The argument just
given is a fixed theorem of $\ZF$ about a coded tree, a sentence
code and the required embedding, or of $\ZFC$ in the choice case.

In $\PA$ construct the tree and a proof verifying the numerical
checks on its code. Instantiate that fixed theorem and supply
the single scheme axiom at order $(h+1)d$. Finally generate,
along the syntax tree of $a$, a proof of equivalence between set
satisfaction of its numeral code and $\widehat a$. Use the operation
definitions for terms and the same $\omega$ at each quantifier.
This is a transformation of proofs, with no truth predicate for
unrestricted arithmetic in $\PA$. It gives the missing implication.
\end{proof}

\begin{cor}\label{choice:extend}
Let $T_{\rm ext}^-$ be $\ZF$ with unboundedly many extendible
cardinals. Here $\kappa$ is extendible if for every $\alpha>\kappa$
there is an elementary $f:V_\alpha\to V_\beta$ with critical point
$\kappa$ and $f(\kappa)>\alpha$. $\PA$ proves, universally over arithmetic sentence codes
$a$,
$\prov_{T_{\rm ext}^-}(\widehat a)\to\prov_{W^-}(\widehat a)$.
The same implication holds with choice added to both sides.
\end{cor}
\begin{proof}
Work in $\ZF+E(1)$. For $u_0<\alpha<u_1$ the restriction
$e\upharpoonright V_\alpha:V_\alpha\to V_{e(\alpha)}$ belongs
to $V_{u_2}$ and moves $u_0$ above $\alpha$. Reflect existence
with parameters $u_0,\alpha$ to $V_{u_1}$. This says exactly that
$u_0$ is extendible in that rank. For each $\beta<u_0$ reflect
existence of an extendible above $\beta$ to $V_{u_0}$. This rank
therefore verifies the given proof line by line. Eliminate arithmetic
satisfaction as in the theorem and apply Lemma~\ref{upper:translate}.
With choice the same ranks satisfy choice.
\end{proof}
\section{The comparison with finite orders of hugeness}\label{sec:huge}

For this section work in $\ZFC$. We state the measure convention
explicitly, since the order and the critical point both matter.

\begin{defn}\label{huge:def}
For $n\ge1$ let $H(n,\kappa)$ assert that there are uncountable
cardinals $\kappa=\kappa_0<\cdots<\kappa_n=\tau$ and a proper
$\kappa$-complete ultrafilter $U$ on $I=\Pow(\tau)$ satisfying
\begin{equation}\label{concentration}
 \{x\in I:\forall i<n\ \otp(x\cap\kappa_{i+1})=\kappa_i\}\in U .
\end{equation}
Require $U$ to be fine, so $\{x\in I:\alpha\in x\}\in U$ for every
$\alpha<\tau$, and normal, so for every sequence $X_\alpha\in U$
indexed by $\alpha<\tau$ we have
$\{x\in I:\forall\alpha\in x\ (x\in X_\alpha)\}\in U$.
Completeness concerns intersections of length strictly below
$\kappa$. We use the measure characterization in
\cite[\S1]{aspero-friedman}. Write
\[
 H(n)=\exists\kappa\,H(n,\kappa),\qquad
 \THuge=\ZFC+\{H(\num n):n\ge1\}.
\]
\end{defn}

\begin{prop}\label{prop:huge}
$\ZFC$ proves the universal closures for $n,m\in\omega$ with $n\ge1$
and for arbitrary $\kappa$ of
\begin{equation}\label{huge:bounds}
 E(n,\kappa)\ \Longrightarrow\ H(n,\kappa),\qquad
 H(m+2,\kappa)\ \Longrightarrow\ E(m,\kappa).
\end{equation}
Consequently $\PA$ proves for every pure sentence code $b$ that
$\prov_{\TE^+}(b)\leftrightarrow\prov_{\THuge}(b)$.
\end{prop}
\begin{proof}
From $E(n,\kappa)$ take $\kappa_i=u_i$ and $\tau=u_n$.
With choice the condition in Lemma~\ref{upper:layers} implies
strong inaccessibility, since singularity gives a shorter cofinal
sequence and a failure of the strong limit property gives a surjection
from a lower power set. Put $s=e''\tau$. For $X\subseteq I$ put
$X\in U$ if $s\in e(X)$. The relevant sets and sequences up to
length $\tau$ are in the domain rank, whose limit height exceeds
$\tau$. We have $s\in e(I)$. Images of complements give the
ultrafilter property. Intersections of fewer than $\kappa$ sets
are preserved term by term because the indices are fixed.
The elements $e(\alpha)$ of $s$ give fineness, and checking the
image of a diagonal intersection at those very elements proves
normality. Finally $s\cap e(\kappa_{i+1})=e''\kappa_{i+1}$ has
order type $\kappa_{i+1}=e(\kappa_i)$, giving \eqref{concentration}.

Conversely, from $H(n,\kappa)$ take the ultrapower of
$B=V_{\tau^+}$ by $U$, using all functions $I\to B$. For each
formula the truth equivalence follows by induction on its code
using set satisfaction. At an existential step choose witnesses
on the set of indices where they exist, filling the other entries
arbitrarily. The ultrapower is well founded, since otherwise one
could choose a descending sequence and representatives, then
intersect the countably many sets where consecutive membership
relations hold. This would give an actual descending sequence.
Collapse to a transitive $M$ and write $j:B\to M$ for the resulting
embedding.

Every function into $\beta<\kappa$ is constant on a set in $U$,
by completeness applied to the complements of its fibers.
Induction on $\beta$ therefore shows that $j$ fixes all ordinals
below $\kappa$. For the class of the identity function we have
\[
 s=[x\mapsto x]=j''\tau,\qquad
 j(\kappa_i)=\otp(s\cap j(\kappa_{i+1}))=\kappa_{i+1}\quad(i<n).
\]
Fineness gives one inclusion for $s$. If $[f]\in s$ differs from
every $j(\alpha)$, the diagonal intersection of the sets
$\{x\in I:f(x)\ne\alpha\}$ contradicts $f(x)\in x$ almost everywhere.
Now use \eqref{concentration} and correctness of order types in
the transitive collapse. In particular $\kappa$ is the critical
point.

We spell out the closure needed to turn the target into an actual
rank. Given $\pair{a_\alpha:\alpha<\tau}$ in the universe with
$a_\alpha=[f_\alpha]\in M$, choose the representatives simultaneously.
The function sending $x$ to the function
$\pair{f_\alpha(x):\alpha\in x}$ with domain $x$ has values in
$B$ by regularity of $\tau^+$. Its class has domain $s$ and value
$a_\alpha$ at $j(\alpha)$. In $M$ compose it with the increasing
enumeration of $s$. Indeed $B$ contains an increasing enumeration of
every subset of $\tau$ and its ordinal domain by the finite rank
bound. Elementarity gives such an enumeration in $M$ for $s\subseteq
j(\tau)$, and transitivity gives its true order type $\tau$.
Composition and taking ranges also transfer from $B$. This recovers the given sequence in $M$.
Thus every subset of $M$ of size at most $\tau$ belongs to $M$
as well, by taking ranges and treating the empty set separately.

The cardinal $\kappa$ is strongly inaccessible. A cofinal map
from a smaller ordinal or a surjection from $\Pow(\beta)$,
$\beta<\kappa$, onto $\kappa$ would have image under $j$ with
unchanged domain and values. For the power set, each subset of
$\beta$ is fixed and all are in $M$, giving exactly the same
domain. Neither map could have the required range after taking
images. Transfer inaccessibility successively to the $\kappa_i$.
The source $B$ computes it correctly and $M$ cannot miss a failure
of regularity or of the strong limit property at these cardinals.
A short cofinal sequence or an injection into a smaller power set
would belong to $M$ by the closure just proved. Hence $\tau$ is
strongly inaccessible. By rank induction $V_\tau\subseteq M$,
since $|V_\alpha|<\tau$ for every $\alpha<\tau$.

For $n=m+2$ restrict $j$ to $V_{\kappa_{m+1}}$. Its target rank
in $M$ is exactly $V_\tau$ in the universe. The critical sequence
through $\kappa_m$ lies in the source, proving $E(m,\kappa)$.
The two proofs of \eqref{huge:bounds} are uniform set-theoretic
proofs about finite sequences and set satisfaction. In $\PA$
replace each scheme line by the corresponding numeral instance,
adjusting the order as indicated. This works for arbitrary pure
conclusions.
\end{proof}

\subsection{What changes when the critical point may change}

One fewer order suffices for a different conclusion. From $H(m+1)$
use the same ultrapower and put $\rho=\kappa_m+\omega<\tau$.
The graph of $j\upharpoonright V_\rho$ is in $M$ by closure,
since the source has size below $\tau$ and its elements belong
to $M$. The source rank is correct there and the target is
$j(V_\rho)$. Applying $j$ to the formula for set satisfaction,
with codes fixed and finite assignments mapped pointwise, verifies
elementarity in $M$. The target height is below $j(\tau)$.
Consequently $M$ has a witness to $E(m)$ with target height below
$j(\tau)$. Reflect existence, without naming the critical point,
to $B$. The reflected witness has target height below $\tau$ and
belongs to $V_\tau$. Its correctness is absolute by the rank
calculation in Lemma~\ref{upper:layers}. Thus $V_\tau$ satisfies
$\ZFC+E(m)$ and the ground universe has $E(m)$ too.

In the other direction the measure derived from $E(n)$ already
belongs to $V_{e(u_n)}$. This last height is strongly inaccessible
and the measure and all sequences testing its properties have
rank bounded by $u_n$ plus a finite amount. Thus this rank satisfies
$\ZFC+H(n)$. In the ambient theory, verifying proof lines by set satisfaction
in each rank model gives consistency of the corresponding theory. By the second incompleteness theorem, if $\ZFC+E(m)$ is
consistent it does not prove $H(m+1)$, and if $\ZFC+H(n)$ is
consistent it does not prove $E(n)$. These fixed-order distinctions
are compatible with the equivalence of the two schemes.
\section{Recovering choice in a rank model}\label{sec:choice}

We return to $\ZF$. Our aim is to force a rank satisfying
$\ZFC+E(m,\kappa)$ from $E(m+1,\kappa)$. We will keep the original
critical point. The construction uses a variant of Woodin's
partial-function collapse and the direct and inverse limits discussed
in \cite{woodin,abl,spoerl}. We give the local argument since we
need to know exactly how many points of the critical sequence are
used, and which part of the embedding can be lifted.

Fix a witness $e$ to $E(m+1,\kappa)$ and write
\[
\begin{gathered}
 \kappa_i=u_i,\qquad \Lambda=\kappa_{m+1},\qquad
 \Theta=\kappa_{m+2}=e(\Lambda),\\
 U=V_\Theta,\qquad j=e\upharpoonright V_\Lambda:V_\Lambda\to U .
\end{gathered}
\]
In this and the following section call an uncountable cardinal $\delta$ strongly
inaccessible if no $V_a$ with $a<\delta$ maps cofinally into
$\delta$. This implies regularity and is the form needed without
choice. Lemma~\ref{upper:layers} applies up to and including
$\Theta$. In particular $\sup j''\Lambda<\Theta$ by regularity,
and $j$ itself belongs to $U$, since the rank of each image is bounded
by the image of an ordinal below $\Lambda$. We will first obtain
a supply of stages at which dependent choice can be increased.
We will then stop the iteration at a closure point and lift the
map only where the two required ranks have stabilized.

\subsection{Names, short sequences and collapse}

We use set forcing, with stronger conditions smaller. Statements in
generic extensions stand for assertions of the forcing relation.
We use the forcing theorem in $\ZF$ for each fixed formula. In
particular, below a condition forcing an existential statement,
conditions forcing an instance with some name are dense. This
follows from the negation and universal clauses of the forcing
relation. We never select a single name for an arbitrary forced
existential at the original condition. When codes vary in a set
structure we apply forcing to the fixed formula $\satset$.
Several elementary facts in the absence of choice will be useful.

For a forcing $P$ let $\mathcal D_0(P)=\varnothing$, let
$\mathcal D_{a+1}(P)=\Pow(\mathcal D_a(P)\times P)$, and take
unions at limits. Every member of $V_a$ of an extension has a
name in $\mathcal D_a(P)$. To see the successor step, given a name
for a subset of the preceding rank, take all pairs of a lower name
and a condition forcing that name to belong to the proposed set.
The truth lemma and the preceding step identify its value. The
same construction gives a uniform name for a uniquely specified
value of bounded rank, using a successor name level above the rank bound if necessary
and a default value off the condition
where the specification is required. This uses no simultaneous
choice of names for arbitrary existential assertions.

If $P\in V_\delta$ for $\delta$ strongly inaccessible, the name
levels for $a<\delta$ belong to $V_\delta$ by induction, using
regularity to bound ranks at limits. Thus $V_\delta[G]=V[G]_\delta$.
The cardinal $\delta$ remains strongly inaccessible. Otherwise a
condition would force a cofinal map from some $V_a$ to $\delta$.
For each pair of a condition below it and a name in
$\mathcal D_a(P)$ read the decided ordinal value if there is one,
and zero otherwise. Density of decisions would give a cofinal
map from a set of rank below $\delta$ in the ground universe,
a contradiction.

If an elementary map takes each condition of a source generic into
a target generic for the image forcing, send each name value to
the value of the image name. This is well defined by transferring
the forcing relation for equality. Truth and its negation transfer
by the forcing theorem, giving an elementary lift. When the assertion
to be transferred concerns all codes for a set structure, we apply
this argument to the single formula for set satisfaction.

Write $\DC_\eta$ for the assertion that every rule on a nonempty
set giving a nonempty set of successors to every history of length
less than $\eta$ has a legal sequence of length $\eta$. A first
failure must occur at an infinite regular cardinal. Every legal history can be extended by one term, excluding all
successor lengths, finite or infinite, as first failures. If a first failure
were at a limit of smaller cofinality, split the length into
successive intervals along a shorter cofinal sequence. Each history
can be extended through the next interval by the corresponding
shorter instance, and the shorter instance for the number of
intervals chooses successive extensions. Their union gives the
required sequence. This also rules out a noninitial limit ordinal
as a first failure.

Under $\DC_{<d}$, a $<d$-closed forcing adds no sequences of
length less than $d$ of elements of a ground set and preserves
$\DC_{<d}$. For the first assertion build a descending sequence
deciding one entry at a time. At each limit take a lower bound
before deciding the next entry, and take a final lower bound.
For the second, start with names for the rule and its underlying
set. At a step, strengthen to force an allowed successor represented
by a name from the domain of the underlying set name. Such pairs
of a condition and a name are dense as possibilities below a
condition forcing the preceding history legal, by the truth lemma.
Use the ground instance of dependent choice on these pairs, with
arbitrary defaults on illegal histories. A final lower bound forces
the resulting sequence to be legal. This argument also preserves
regularity of $d$ when $d$ was regular.

For an infinite regular cardinal $d$ and a strongly inaccessible
$\nu>d$, let $R(d,\nu)$ consist of partial functions
\[
 t:d\times\nu\rightharpoonup V_\nu,\qquad
       |\dom t|<d,\qquad t(u,v)\in V_{v+1}.
\]
Extension is strengthening. A well-orderable family of fewer than
$d$ pairwise compatible conditions has a union which is a condition.
The domains have a common ambient well-order, and the order type
of each restricted well-order is below $d$. Regularity bounds these
order types jointly. The square law for well-ordered infinite
cardinals bounds the union, without choosing enumerations.
In a generic extension every old $V_a$, $a<\nu$, injects into $d$.
For each member of that rank it is dense to put it in a free position
of column $a$. Use the least occurrence of each value.

\subsection{Raising the length of dependent choice}

\begin{lemma}\label{self:jump}
In $U$, suppose $P$ forces that $\dot d$ is an infinite regular
cardinal and that $\DC_{<\dot d}$ holds. There are arbitrarily
large ground-model strongly inaccessible $\nu$ with
$P,\dot d\in V_\nu$ such that $P$ forces $d<\nu$ and
$P*R(d,\nu)$ forces regularity of $\nu$ and $\DC_{<\nu}$.
The second forcing is computed in the first extension.
\end{lemma}
\begin{proof}
By $V_{\kappa_0}\prec U$ it suffices to prove the assertion
in $V_{\kappa_0}$. Fix the parameters and a proposed lower
bound there. Write
\[
             \delta=\kappa_0,\qquad B=V_{\kappa_1},
                    \qquad C=V_{\kappa_2}.
\]
We have $V_\delta\prec B\prec C$. The case $m=0$ is included,
with $C=U$. We show in $B$ that $\nu=\delta$ works, then reflect
existence to $V_\delta$.

Let $H$ be $P$-generic. Both $P$ and its elements are fixed by
$h=e\upharpoonright B$. This map lifts to $h_H:B[H]\to C[H]$,
fixing $V_\delta[H]$ pointwise by low-rank names. In particular
$d=\dot d^H<\delta$. In $C[H]$, split the columns at $\delta$.
\[
                   R(d,\kappa_1)=R(d,\delta)\times T .
\]
The first factor agrees with the one computed in $B[H]$.
Every condition in it belongs to $V_\delta[H]$, since its column
indices form a bounded subset of $\delta$ by regularity and the
values have the indicated rank bounds. Thus the individual
conditions are fixed, while the forcing as a whole maps to the
product. For a product generic $g\times k$ we obtain
\begin{equation}\label{short:lift}
                  h^*:B[H][g]\longrightarrow C[H][g\times k].
\end{equation}
For every set $X$ on the left the restriction $h^*|_X$ is a set
on the right. Initially $h\in C$ because
$\sup h''\kappa_1<\kappa_2$. At either lift, pair the values of
the names in the domain of a name for $X$ with the values of their
image names and restrict the resulting relation to $X$. Equality
of name values makes this a function. This explains why no extra
rank above $C$ is needed.

On the left $\delta$ is still regular. A cofinal sequence of
length below $\delta$ would be sent to a sequence cofinal in
$\kappa_1$ with the same length and the same entries. Closure gives
$\DC_{<d}$. All ordinals below $\delta$ now inject into $d$ by
the collapse. By the first-failure observation it remains to prove
$\DC_d$.

Fix on the left a rule on a set $X$. On the right $X$ can be
well ordered. Indeed the domain of an $R(d,\delta)$-name for it
belongs in $C[H]$ to some rank below $\kappa_1$. The larger collapse
well orders that domain, so choose the earliest name for each
value in $X$. Every sequence of length less than $d$ of elements
of $X$ on the right is already on the left. To verify this, start
in $C[H]$ with $\DC_{<d}$. Both factors are $<d$-closed, and
after adjoining $g$ the old tail $T$ is still closed, since no new
short sequences of its conditions were added. Adding $k$ therefore
adds no such sequences of elements of $X$. Moreover
\[
                 B[H][g]=(C[H][g])_{\kappa_1}
\]
by the small-forcing calculation, and the sequences have rank
below $\kappa_1$.

On the right recursively take for $d$ steps the earliest value
allowed by the \emph{original} rule. Every proper history belongs
to the left structure, so the rule applies to it. Apply the set
function $h^*|_X$ term by term to this sequence. Since $d<\delta$,
the image of each proper history agrees with the corresponding
prefix of the new sequence. Thus the new sequence obeys the image
rule. Elementarity of \eqref{short:lift} gives a legal sequence on
the left. Any condition purporting to force a failure there could
be extended by the second generic in this argument, yielding the
same contradiction. This proves the forcing assertion in $B$ and
finishes the reflection.
\end{proof}
\section{Unions in the tail and the final lift}\label{sec:lift}

We describe the recursion in $U$ without parameters so that $j$
will carry each sufficiently short initial segment to the
corresponding longer one. At stage $\xi$ the ordinal $\gamma_\xi$
is chosen in the ground model. The cardinal $d_\xi$ is computed
in the $Q_\xi$ extension. The invariant is
\begin{equation}\label{self:req}
 Q_\xi\Vdash
   d_\xi\ge\gamma_\xi,\quad d_\xi\text{ is an infinite regular
   cardinal},\quad \DC_{<d_\xi}.
\end{equation}
Start with trivial $Q_0$ and $\gamma_0=d_0=\omega$.
At a successor take the least $\nu>\gamma_\xi$ supplied by
Lemma~\ref{self:jump} for $Q_\xi,\dot d_\xi$. Set
\[
 Q_{\xi+1}=Q_\xi*R(d_\xi,\nu),\qquad
                         \gamma_{\xi+1}=d_{\xi+1}=\nu .
\]
In particular $Q_\xi\in V_{\gamma_{\xi+1}}$ and $d_\xi$ is forced
below $\gamma_{\xi+1}$. At a limit $\rho$ put
$\gamma_\rho=\sup_{\xi<\rho}\gamma_\xi$. If $\gamma_\rho$ is
strongly inaccessible in the ground model, then $\gamma_\rho=\rho$
by regularity and strict increase. Take a direct limit and put
$d_\rho=\gamma_\rho$. Otherwise take an inverse limit and use
$d_\rho=(\gamma_\rho^+)^{U[G_\rho]}$. We verify the limit clauses
below.

\subsection{Forcing conventions for the iteration}

A condition lists its supported coordinates and names. Absent
coordinates are empty functions, and the support must be bounded
below each direct limit, including the length itself if it is a
direct limit. At coordinate $\xi$ use all bounded names forced
legal by the top condition. For instance the name level
$\mathcal D_{\gamma_{\xi+1}+\omega+1}(Q_\xi)$ suffices for the
graphs involved. A locally specified value can be made total by
the default construction of the preceding section. For an ordinal
$d_\rho$ specified uniquely in the extension, use pairs of canonical
ordinal names with conditions forcing membership in it. The possible
values form a bounded set since deciding conditions each give just
one value. These choices make the recursion definable.

Set $p\le t$ when at every coordinate $\xi$ the prefix
$p\upharpoonright\xi$ forces $p(\xi)$ to extend $t(\xi)$.
One may replace a prefix by a stronger one while keeping the rest
of a condition. One may also put an empty prefix before any tail
because the coordinate names were chosen globally legal.

Suppose we have constructed $Q_\eta$ and verified \eqref{self:req}
at all $\xi<\eta$. Fix $\alpha<\eta$. In a $Q_\alpha$ extension
by $H$, take as tail conditions the ground tails on $[\alpha,\eta)$
and put
\[
                  p\le_H t\quad\longleftrightarrow\quad
              \exists s\in H\ (s\cup p\le s\cup t).
\]
Directedness of $H$ and replacement of a prefix prove transitivity.
The splitting into a prefix and a constant name for a tail gives
a dense embedding into the two-step forcing with this tail order,
identifying mutually extending conditions only for forcing equivalence.
We work with the preorder of concrete ground tails when deciding
names and forming coordinate unions. Indeed one can strengthen
to decide a tail since it belongs to a ground set. A ground
comparison gives the forced comparison. Conversely, if a prefix
forces the comparison of two fixed tails, a dense set of its
strengthenings witnesses the comparison in the ground order. To
check any intermediate coordinate below a proposed strengthening
of the left condition, strengthen its prefix further to one of
these witnesses. The resulting condition forces the required
coordinate comparison. Density gives the comparison already at
the original coordinate prefix. This also verifies the factorization
at inverse limits.

\begin{lemma}[Unions of directed families]\label{lift:union}
Suppose $r\in Q_\alpha$ forces that $\dot D$ is a downward directed
family of tails. Assume the union of the supports of all tails
possibly in $\dot D$ below $r$ is legal. Assume also that for
$\alpha\le\xi<\eta$, in every $Q_\xi$ extension containing $r$
the set of values
$\{p(\xi)^{G_\xi}:p\in D\}$ has cardinality below $d_\xi$.
Then some ground tail $q$ is forced by $r$ to be a lower bound
of $D$.
\end{lemma}
\begin{proof}
Use the stated support. At $\xi$ take a bounded name for the union
of the indicated values, with empty default if the data do not
apply or the union is illegal. We prove simultaneously for all
$s\le r$ in $Q_\alpha$ and all ground tails $p$ with
$s\Vdash p\in\dot D$ that
\begin{equation}\label{ground:comparison}
 (s\cup q)\upharpoonright\xi\le(s\cup p)\upharpoonright\xi
                      \qquad(\alpha\le\xi\le\eta).
\end{equation}
The initial comparison is equality. At a limit the already proved
coordinate comparisons suffice, since the support is legal.

For the successor step let $G_\xi$ contain
$(r\cup q)\upharpoonright\xi$, and let $H$ be its prefix generic
at $\alpha$. If $s\in H$ strengthens $r$, the same tail prefix of
$q$ with $s$ substituted is in $G_\xi$. A common strengthening
of the two original conditions extends that splice.
For $t,p\in D$ with $t\le_H p$, strengthen the witnessing prefix
inside $H$ to force $t\in\dot D$ and to extend $r$. By the
induction hypothesis the corresponding prefix with tail $t$ is
in $G_\xi$. The ground comparison witnessing $t\le_H p$ thus
implies $t(\xi)^{G_\xi}$ extends $p(\xi)^{G_\xi}$.
Directedness now gives pairwise compatibility of the coordinate
values. Their size bound makes their union legal in the collapse.
This proves the next coordinate of \eqref{ground:comparison}
for every $s,p$ as stated. At $\eta$ each $p\in D$ has some
$s\in H$ forcing its membership, so the ground comparisons witness
$q\le_H p$. The argument never infers membership of a condition in
a filter just from membership of its shorter projections.
\end{proof}

\subsection{Closure and the two kinds of limit}

The tail after $\alpha$ is $<d_\alpha$-closed. To see this, take
a descending sequence there, and choose $r\in H$ deciding its
length $\mu$ and forcing $\mu<d_\alpha$ and descent. Its range is
directed. At $\alpha$ the required size bound is immediate. For
$\xi>\alpha$ it follows from $\mu<\gamma_{\alpha+1}\le d_\xi$.
For a direct limit $\alpha<\rho\le\eta$, each possible sequence
entry has bounded support below $\rho$. To bound them simultaneously
use a ground function on $\mu\times Q_\alpha$. If a condition
below $r$ decides the indicated entry, return the supremum of the
successors of its support positions below $\rho$, otherwise return
zero. Every possible entry is covered by a decision. Since
$\mu<\rho$ and $Q_\alpha\in V_{\gamma_{\alpha+1}}\subseteq V_\rho$,
strong inaccessibility in the ground universe bounds the range
strictly below $\rho$. This uses no choice of deciding conditions.
Lemma~\ref{lift:union} now proves closure. The tail therefore
preserves $d_\alpha$ as regular, preserves $\DC_{<d_\alpha}$ and
adds no shorter sequences of old elements.

At a limit $\eta$ the regular cardinals and dependent choice obtained
at successor stages persist by this closure. Thus $\gamma_\eta$ is
still a cardinal and $\DC_{<\gamma_\eta}$ holds. If the limit is
direct, for each $\mu<\eta$ choose a successor $\alpha<\eta$ with
$\gamma_\alpha>\mu$. The small forcing $Q_\alpha$ preserves
regularity of $\eta$, and its tail adds no ordinal sequence of
length $\mu$. Hence $\eta$ remains regular.

For an inverse limit the ground $\gamma_\eta$ is singular. Indeed
a regular limit of the strongly inaccessible successor-stage heights
would itself be strongly inaccessible in our sense. A cofinal image
of a fixed lower $V_a$ would have order type that regular cardinal.
Enumerating the image in order would give a surjection from $V_a$
onto each sufficiently large intervening inaccessible cardinal,
which is impossible. A short ground cofinal sequence still witnesses
singularity in the extension. By the regularity of the first length
at which dependent choice can fail, we get
$\DC_{<\gamma_\eta^+}$. This successor cardinal is regular there.
Otherwise a cofinal sequence of length at most $\gamma_\eta$
would allow us, by the dependent choice just established, to choose
surjections from $\gamma_\eta$ onto its nonzero terms. Combining
them and using the square law would give a surjection onto
$\gamma_\eta^+$. This proves \eqref{self:req} in the remaining
case and justifies the recursion.

\subsection{Stopping the iteration}

Every club in $\Theta$ contains a strongly inaccessible cardinal.
First consider a club $C$ in $\kappa_0$. The set $e(C)$ contains
$e''C=C$ and is closed in $\kappa_1$, hence contains $\kappa_0$.
This is a strongly inaccessible point in the target. Reflect the
existence assertion to obtain such a point in $C$. Testing this
property of a cardinal needs only finitely many additional ranks,
including all subsets used as clubs and the maps testing strong
inaccessibility. Transfer it successively to $\Theta$.

In the ground universe take a strongly inaccessible $\delta<\Theta$
such that
\begin{equation}\label{closure:point}
 \sup j''\Lambda<\delta,\qquad
   \xi<\delta\ \Longrightarrow\
                 \gamma_\xi<\delta\ \land\ Q_\xi\in V_\delta .
\end{equation}
Indeed the recursion inside the set $U$ defines in the ground
universe the function
$\xi\mapsto\max\{\gamma_\xi,\operatorname{rank}(Q_\xi)\}$
on $\Theta$. Its closure points form a club. For unboundedness
iterate strict bounds on initial-segment values countably many
times and take a supremum, using regularity. Closedness follows
by taking unions of initial segments. Intersect with the final
segment given by the first inequality. For each $\kappa_i\le\Lambda$
the same closure under the recursion follows from
$V_{\kappa_i}\prec U$. Consequently for each of these heights
$\zeta$, and for $\zeta=\delta$, we have $\gamma_\zeta=\zeta$
and a direct limit
\[
                   Q_\zeta=\bigcup_{\xi<\zeta}Q_\xi
                                    \subseteq V_\zeta .
\]

Let $G$ be $Q_\delta$-generic and $G_\xi$ its initial segments.
Work for now over $U$. Each such $\zeta$ is regular in the full
extension by the direct-limit argument and subsequent closure.

\begin{lemma}[Stabilization]\label{stabilize}
For every $a<\zeta$ there is a successor $\xi<\zeta$ such that
\[
             U[G]_a=U[G_\xi]_a,\qquad
             U[G_\xi]\models |V_a|<d_\xi .
\]
\end{lemma}
\begin{proof}
Induct on $a$. The empty rank is immediate. Once a rank has
stabilized with the size bound, all its subsets in the final
extension were already present at that stage. Code a subset by its
characteristic function on a well-ordered set of size below $d_\xi$
and use tail closure. Thus the successor rank has stabilized too.
Choose a later collapse whose column range includes this rank.
It injects the rank into the cardinal used for the collapse, which
is strictly smaller than the new successor-stage cardinal.

At a limit $a$ take a common bound below $\zeta$ on the first
witnessing stages for $b<a$. For precision, the ground model $U$
can collect for the stages under consideration the sets of bounded
names for the ranks, the names of $d_\xi$ and bounded names for
possible injections. The latter are relations on a rank and an
ordinal and need only finitely many extra ranks above the two.
Evaluating these sets with the prefix generics defines the required
tests in $U[G]$, so the function of least witnessing stages exists
there. Regularity of $\zeta$ bounds it. At a stage beyond the bound
the union of the lower ranks has stabilized. Collapse it at a later
stage as in the successor step.
\end{proof}

In particular $U[G]_\delta\models\ZFC$. Each lower rank is well
orderable and has size below the regular cardinal $\delta$.
Separation is obtained by taking subsets and replacement by bounding
the ranks of the image of a set of size below $\delta$. This argument
using set satisfaction covers all scheme codes.

\subsection{A condition capturing the image of the generic}

For each $\theta<\Lambda$ we have $j(Q_\theta)=Q_{j(\theta)}$,
compatibly with restriction of conditions. This follows from the
parameter-free recursion and $V_\Lambda\prec U$. Thus
$j''Q_\Lambda\subseteq Q_\delta$ and $j|_{Q_\Lambda}$ is a set in
$U$. We do not use $j(Q_\Lambda)$, since the entire forcing need
not belong to the domain rank.

The conditions in $Q_{\kappa_0}$ are individually fixed. Therefore
$j''G_{\kappa_0}\subseteq G_{\kappa_1}$ is forced by the top
condition. At step $0\le i\le m$ put $\beta=\kappa_{i+1}$.
Suppose $r\in Q_\beta$ forces $j''G_{\kappa_i}\subseteq G_\beta$.
Let $\eta=\kappa_{i+2}$ if $i<m$, and $\eta=\delta$ if $i=m$.
For $p\in G_\beta$ the prefix of $j(p)$ at $\beta$ is
\[
          j(p)\upharpoonright\beta
                    =j(p\upharpoonright\kappa_i)\in G_\beta .
\]
These image conditions belong to $Q_\eta$ by the direct-limit
description and \eqref{closure:point}. Let $D$ consist of their
tails from $\beta$ onwards. They are directed for $\le_{G_\beta}$.
For two source conditions take a common strengthening in the source
filter. The prefix of its image belongs to $G_\beta$ and witnesses
the two tail comparisons.

We apply Lemma~\ref{lift:union} at $\alpha=\beta$. Its two bounds
come from different arguments.
\begin{enumerate}
\item At any direct limit $\beta<\rho\le\eta$ each image support is
bounded below $\rho$. The bounds for all $p\in Q_\beta$ are jointly
bounded there, since $Q_\beta\subseteq V_\beta$ and $\rho$ is
strongly inaccessible in the ground model. Use the ground map
assigning the individual support bound to $p$.
\item At a coordinate $\beta\le\xi<j(\theta)$ for some $\theta<\beta$,
the name $j(p)(\xi)$ is determined by $p\upharpoonright\theta$.
The set $Q_\theta\in V_\beta$ has size below $\beta$ in $U[G_\beta]$.
Indeed choose $\nu+1<\beta$ with
$\operatorname{rank}(Q_\theta)<\gamma_{\nu+1}$. The collapse at
$\nu$ injects this old set into $d_\nu<\gamma_{\nu+1}<\beta$.
The injection persists. Thus there are fewer than $d_\xi$ possible
values of the coordinate in any further prefix extension, since
$d_\xi\ge\beta$. If $\xi\ge\sup j''\beta$, every such coordinate
is empty by bounded support of each $p$ at the direct limit
$\beta$.
\end{enumerate}
No size bound on the whole family $D$ is needed. The lemma gives
a tail $q$ so that $r\cup q$ forces
$j''G_\beta\subseteq G_\eta$, using the prefix inclusion and the
factorization. In the ground model make these $m+1$ finite
extensions. We obtain a condition forcing
\begin{equation}\label{master}
                         j''G_\Lambda\subseteq G_\delta .
\end{equation}

\subsection{Lifting only at a stable stage}

\begin{theorem}\label{lift:theorem}
The following statement of pure set forcing is provable in $\ZF$.
\begin{equation}\label{lift:forcing}
\begin{split}
 \forall m\in\omega\ \forall\kappa\ \bigl(E(m+1,\kappa)
 \ \longrightarrow\ \exists P\,\exists p\in P\,\exists\delta\quad\\
       p\Vdash_P V_{\check\delta}\models
                    \ZFC+E(\check m,\check\kappa)\bigr).
\end{split}
\end{equation}
\end{theorem}
\begin{proof}
Below the condition of \eqref{master} put
$\rho=\kappa_m+\omega<\Lambda$, so $j(\rho)=\Lambda+\omega<\delta$.
Apply Lemma~\ref{stabilize} with $\zeta=\Lambda$, $a=\rho+1$,
and choose a successor witness $\xi<\Lambda$.
Since $Q_\xi\in V_\Lambda$ we have
$V_\Lambda[G_\xi]=U[G_\xi]_\Lambda$. This source sees
$|V_{\rho+1}|<d_\xi$, because $d_\xi=\gamma_\xi<\Lambda$ and the
injection graph still has rank below $\Lambda$. By \eqref{master}
the images of conditions in $G_\xi$ belong to $G_{j(\xi)}$.
The name construction therefore lifts $j$ to
\[
                     V_\Lambda[G_\xi]\longrightarrow U[G_{j(\xi)}].
\]
Transfer the size assertion. The target sees
$|V_{j(\rho)+1}|<d_{j(\xi)}$. On each side the remaining tail
adds no subsets of any of the relevant lower ranks, since such
subsets are coded by sequences shorter than the corresponding
cardinal. Induction on rank, taking unions at limits, identifies
both ranks with the full-extension ranks.

Restrict the lifted map to height $\rho$. By transfer of the set
satisfaction formula, all codes being fixed and assignments mapped
pointwise, it is elementary into the rank of height $j(\rho)$.
Its graph is a set by pairing name values with image name values
as in \eqref{short:lift}. The required ground restriction is in
$U$. Its action on ordinals is unchanged, so the critical point
is $\kappa_0$ and the orbit through $\kappa_m$ is retained.
The graph and this finite orbit have rank below $\delta$.

Finally a generic over the whole ground universe is generic over
$U$, and $Q_\delta\in U$ preserves correctness of ranks below
$\Theta$ by the small-forcing calculation. The rank of height
$\delta$ in the full extension therefore satisfies the assertion
just proved over $U$, including $\ZFC$. This proves
\eqref{lift:forcing}.
\end{proof}

\begin{cor}\label{lift:proof}
$\PA$ proves, universally over arithmetic sentence codes $a$,
$\prov_{\TE^+}(\widehat a)\leftrightarrow\prov_{\TE}(\widehat a)$.
\end{cor}
\begin{proof}
For a proof on the left take the largest order $m$ used, or zero
if none was used. In $\ZF+E(\overline{m+1})$ use
Theorem~\ref{lift:theorem} and a proof that the supplied numeral
code passes the syntactic checks. In the forced rank model truncate
the sequence to obtain each required lower order. Verification of
proof lines by set satisfaction shows that a condition forces
$\Sat(\mathcal N,\num a)$. The arithmetic structure and its
finite assignments do not change under set forcing. The ground
satisfaction table satisfies the same recursion, hence by uniqueness
the ground model already has this truth. Eliminate the satisfaction
predicate for the given code as in Theorem~\ref{thm:transfer}.
The other implication is inclusion.
\end{proof}

The extra order in Theorem~\ref{lift:theorem} has a logical purpose.
If $\ZF+E(m)$ is consistent, it cannot prove the corresponding
rank-model assertion using $E(m)$ alone at that order. Verification
in the forced rank and invariance of arithmetic would give a proof
of its own consistency.
\section{External orders, internal orders and one critical point}
\label{sec:orders}

The scheme $\THuge$ gives a proof access to the finitely many
orders whose axioms occur in it. Consider the two single-sentence
extensions
\[
\begin{aligned}
 U_1&=\ZFC+\forall n\in\omega\,(n\ge1\to H(n)),\\
 U_2&=\ZFC+\exists\kappa\,\forall n\in\omega\,(n\ge1\to H(n,\kappa)).
\end{aligned}
\]
The second requires the same critical point, but the measures can
depend on $n$. By \eqref{huge:bounds} one may equivalently use
$E(m)$ and $E(m,\kappa)$ in the respective internal assertions,
starting at $m=0$.

\begin{prop}\label{comparison:three}
For $(T,T')=(\THuge,U_1)$ and for $(T,T')=(U_1,U_2)$,
\begin{equation}\label{comparison:truth}
 T'\vdash\forall a\in\omega\
 \bigl(\operatorname{ArSent}(a)\land\prov_T(\widehat a)
                      \ \longrightarrow\ \Sat(\mathcal N,a)\bigr).
\end{equation}
If $T'$ is consistent, $\PA$ proves neither the implication from
$\Con(T)$ to $\Con(T')$ nor the implication from uniform arithmetic
$\Sigma^0_1$ reflection for $T$ to that for $T'$. Both reverse
implications are provable in $\PA$.
\end{prop}
\begin{proof}
In $U_1$ take any proof in $\THuge$, let $b$ be the largest order
used and use $b=1$ if there is none. By $E(b)$ the strongly
inaccessible rank $V_{e(u_b)}$ satisfies $\ZFC+H(b)$. For each
smaller positive order the same embedding gives the corresponding
measure there by the first half of Proposition~\ref{prop:huge}.
This rank verifies the proof. Its arithmetic satisfaction agrees
with that of the universe, proving the first instance.

In $U_2$ fix the common $\kappa$. For arbitrary $b$ take
$E(b+1,\kappa)$. The restriction from $V_{u_b+\omega}$ to
$V_{u_{b+1}+\omega}$ has its graph in $V_{u_{b+2}}$ and witnesses
$E(b)$ there. Since $V_\kappa\prec V_{u_{b+2}}$, reflect the
existence assertion using only $b$ as parameter. This proves
$V_\kappa\models E(b)$. Now the rank $V_\kappa$ is the same for
all $b$ and has the ambient $\omega$. Thus it satisfies $U_1$.
Verification of proofs in this rank gives the second instance.

Replacing weaker axiom lines by the appropriate consequences of
stronger axioms gives the two downward implications in arithmetic.
By \eqref{comparison:truth} the theory $T'$ proves $\Con(T)$
and uniform arithmetic $\Sigma^0_1$ reflection for $T$, since
set satisfaction and partial truth agree on that class. Either
proposed upward implication in $\PA$, interpreted in $T'$, would
make $T'$ prove its own consistency. Apply the second incompleteness
theorem.
\end{proof}

One can locate the extra induction needed on the Wholeness side
quite precisely. In $W^-$, the assertion that a $j$-orbit of length
$n+1$ starts at the critical point $\kappa$ is $\Sigma_1(j)$.
Existentially quantify the sequence and auxiliary sets and check its
entries by bounded ordered-pair formulas. The initial case and
extension by one term are provable. If we allow induction for this
one formula, there is an orbit through $m+2$ for every $m$. Once
the sequence is a set, use the restriction of $j$ to a set containing
its entries as a set parameter. Pure induction verifies increase and
the limit property. The restrictions from Lemma~\ref{upper:translate}
then give $\forall m\in\omega\,E(m)$. Separation for $\Sigma_1(j)$
also suffices, by first separating the successful lengths on
$\omega$ and then using pure induction. This explains why the
numeral-by-numeral proof transformation in that lemma must be
distinguished from induction on the orbit assertion itself.
\section{Arithmetic reflection and bounds on witnesses}\label{sec:strength}

Let $\Gamma$ be the translations of the arithmetic $\Pi^0_1$
sentences true in the background arithmetic. On a proof line invoking
such a premise we include its original sentence code and check its
truth by the universal block and bounded evaluation. This defines an
arithmetic proof relation. We make no assumption that $\Gamma$ is
recursively enumerable.

\begin{theorem}\label{comparison:all}
Let $S,T$ be any two theories on the following list.
\[
 W^-,\qquad W^{\cof},\qquad \TE,\qquad
 W^+,\qquad W^{+,\cof},\qquad \TE^+,\qquad \THuge .
\]
Without any consistency assumption, $\PA$ proves
\begin{align}
 &\forall a\in\operatorname{ArSent}\quad
      \bigl(\prov_S(\widehat a)\longleftrightarrow
                      \prov_T(\widehat a)\bigr),\label{comparison:pr}\\
 &\Con(S)\longleftrightarrow\Con(T),\label{comparison:con}\\
 &\LT\longleftrightarrow\RFN^{\rm arith}_{\Sigma^0_1}(S)
 \longleftrightarrow\RFN^{\rm arith}_{\Pi^0_2}(S)
 \longleftrightarrow\Con(S+\Gamma).\label{comparison:rfn}
\end{align}
\end{theorem}
\begin{proof}
Theorem~\ref{thm:transfer}, Corollary~\ref{lift:proof} and
Proposition~\ref{prop:huge} connect the entire list, proving
\eqref{comparison:pr}. Apply this to $0=1$, whose translation
is provably equivalent to the chosen contradiction in each theory,
to obtain \eqref{comparison:con}. In particular this gives the
equiconsistency asked for in \cite[Question 7.3]{jeon}.
Since \eqref{comparison:pr} applies to every closed numeral
instance, Proposition~\ref{prop:upper} and Corollary~\ref{prop:lower}
give the first equivalence in \eqref{comparison:rfn}.

Given a proof of a universal-existential sentence in translation,
take any list of numbers for its universal block. Generate proofs
that their numerals belong to $\omega$, instantiate the universal
quantifiers and apply existential reflection. Induction on the
block length verifies the transformation. Conversely the universal
block may be empty.

If existential reflection fails, negate the false proved instance
and put its negation into universal form. This is a true premise of
$\Gamma$, giving a contradiction. Conversely suppose a contradiction
proof uses the true premises
$\forall\vec z_i\,\eta_i(\vec z_i)$ for $i<r$, with bounded
matrices. Discharge the finite list by the deduction theorem.
At generalization steps the discharged assumptions are closed.
Rename bound variables apart and introduce zero for the variables
unused by a given disjunct. This produces an $S$ proof of the
translation of
\[
        \exists\vec z_0\cdots\exists\vec z_{r-1}\
                          \bigvee_{i<r}\neg\eta_i(\vec z_i).
\]
For $r=0$ the empty disjunction is a fixed false bounded sentence.
The partial truth equations exclude every disjunct, contradicting
existential reflection. These last two transformations also apply
when the recursive base theory is enlarged by a fixed axiom.
\end{proof}

\subsection{Discharging the negation of unboundedness}

For every $S$ on the list we have
\begin{equation}\label{neg}
 \PA\vdash\forall b\in\operatorname{Sent}_{\Pi^0_2}\quad
 \bigl(\prov_{S+\neg\LT}(\widehat b)
                 \longleftrightarrow\prov_S(\widehat b)\bigr).
\end{equation}
Here and below an arithmetic premise adjoined to set theory stands
for its translation. Write $\Box b$ for the arithmetic formula
$\prov_S(\widehat b)$, using the numeral for the indicated code.
We explain the syntactic transformation, since an appeal just to
the truth of reflection would not remove the premise from a proof.

From the left side obtain an $S$ proof of the translation of
$\LT\lor b$. Translate the fixed arithmetic proof of
\eqref{comparison:rfn} into $S$ and instantiate at the numeral for
$b$. Generate, along the matrix and then the two quantifier blocks,
the proof eliminating partial truth for this instance. It follows
that $S$ proves the translation of
$\LT\to(\Box b\to b)$. The two proofs combine to give a proof of
$\Box b\to b$.

Apply the following uniform version of the argument of \cite{loeb}.
Let $\operatorname{Sub}(u,v,w)$ express that substituting the
numeral for $v$ in the distinguished free place of formula $u$
yields code $w$. Use the formula
\[
 H(u)=\bigl(\exists w\,(\operatorname{Sub}(u,u,w)
                 \land\prov_S(\widehat w))\bigr)\to b .
\]
In this display $\widehat w$ inside a provability predicate denotes
the code function for translation. Put $d=H(\cp H)$, where the
argument is the numeral for the code. The computed substitution
and uniqueness of its output give a proof of
$d\leftrightarrow(\Box d\to b)$.

We detail the uniform verification needed to iterate the box.
For an arithmetic sentence code $t$ write $\Box t$ in the form
$\exists p\,C_S(p,t)$. Include in $p$ the computation of the
translation and the full accepting computation of the proof checker.
The predicate $C_S$ can thus be a fixed bounded formula, since
checking the steps of a supplied computation only requires bounded
loops over its entries. Totality and uniqueness of the syntactic
computations prove equivalence with the original presentation in
$\PA$.

For this checker $\PA$ proves the universal closure of
\[
 C_S(p,t)\ \longrightarrow\
 \prov_S\bigl(\cp{\iota(C_S(\num p,\num t))}\bigr).
\]
To construct the proof, simultaneously generate derivations of
true numeral instances and of negations of false ones for the
subformulas of the fixed checker. For atomic formulas compute the
terms using the recursion equations and verify the final comparison.
Boolean steps combine the corresponding proofs by propositional
logic. For a true bounded existential or a false bounded universal
use one witness. For a true bounded universal with bound $b$,
collect the proofs for $i<b$ by induction on the list length.
Generate by successor induction a proof that every $x<\num b$ is
one of the numerals $\num i$ for $i<b$, taking the empty disjunction
to be false. Equality substitution and a case distinction give the
bounded universal. The false existential is dual. These operations
first produce arithmetic proofs, which are translated into $S$.
All the inductions verifying the generators allow $p,t$ to vary.

Append existential introduction on the certificate in the generated
proof and quantify over $p$ in the verifying argument. This gives
$\Box t\to\Box\Box t$ internally, with the second box applied to
the code of the first assertion. Translate the verifying proof into
$S$ and specialize at $d$.
Concatenation and modus ponens give the distribution of the box
over implication. Box the forward fixed-point implication. Using
distribution twice and $\Box d\to\Box\Box d$ gives
$\Box d\to\Box b$. With the proved implication $\Box b\to b$
we get $\Box d\to b$, and the reverse fixed-point implication
gives $d$. Verify this last proof to get $\Box d$, hence $b$.
Each step is a construction on proofs in the arithmetic
interpretation of $S$, verified in $\PA$ by induction on the
corresponding finite codes. The converse in \eqref{neg} is inclusion.

It follows that \eqref{comparison:rfn} holds also with
$S+\neg\LT$ in place of $S$, including
$\LT\to\Con(S+\neg\LT+\Gamma)$. Only the recursive theory $S$
was used in the box argument.

\subsection{Keeping all the inputs at once}

\begin{theorem}\label{growth:main}
Work in $\PA+\LT$. Let $S$ be any of the seven theories, and
let $S'$ be obtained by adjoining either, both or neither of
$\neg\LT$ and $\Gamma$. For every bounded matrix code $\theta$,
parameter list $\vec a$ and proof code $d$, we have
\begin{equation}\label{growth:bound}
\begin{aligned}
 &\Prf_{S'}\bigl(d,\cp{\iota(\forall x\,\exists\vec y\,
                           \theta(\num{\vec a},x,\vec y))}\bigr)\\
 &\quad\Longrightarrow\quad
 \exists k_0\ge1\ \forall k\ge k_0\ \forall x\le k\
       \exists\vec y<q(k)-1\quad\Tr_{\rm bd}(\theta,\vec a,x,\vec y).
\end{aligned}
\end{equation}
The bound is componentwise. Variables may be unused, with evaluation
restricted to the sublist indicated by the free-variable list.
The threshold may depend on all the given data.
\end{theorem}
\begin{proof}
Use the notation for the finite list of true premises in the proof
of Theorem~\ref{comparison:all}. First discharge them. In
$S+\neg\LT$ we obtain a proof of the translation of
\[
 \forall x\,\exists\vec y\,\exists\vec z_0\cdots\exists\vec z_{r-1}\
 \left(\theta(\num{\vec a},x,\vec y)
                    \lor\bigvee_{i<r}\neg\eta_i(\vec z_i)\right).
\]
Indeed in the original disjunct fill the counterexample variables
by zeros. In a premise-failure disjunct use its counterexample
tuple and fill the original witness variables and the other tuples
by zeros. The premises are closed, so $x$ can be generalized.
This is still a universal-existential sentence. Apply \eqref{neg}
and \eqref{comparison:pr} to get a $\TE$ proof. Corollary~\ref{prop:lower}
bounds every component of the combined existential block for all
$x\le k$. Truth of the premises eliminates all the extra disjuncts
by bounded evaluation, leaving the required witnesses.

All the lists here may have internal lengths. Applying the proof
constructions by induction along any finite batch permits the use
of one common trial as in Corollary~\ref{prop:lower}. For existence
at an arbitrary input use $k=\max(k_0,x)$. For the eventual bound
on the original input take $x=k$.
\end{proof}

\begin{cor}\label{growth:program}
In $\PA+\LT$, if $S'$ proves a deterministic program $g$ total,
then the program is total and for every sufficiently large $k$
there is a complete successful computation on that input with code
$c$ such that
\begin{equation}\label{strict}
                         g(k)<c<q(k)-1<q(k).
\end{equation}
The assertion is uniform in the program, numerical parameters and
proof code.
\end{cor}
\begin{proof}
For definiteness use register programs with increment, conditional
zero test with decrement and jump, and halt. The program header
specifies the register count. The first register serves as input
and output and all others start at zero. Include in $c$ the step
count and the entire list of configurations, each containing the
instruction address and all register values. The predicate
$\operatorname{Run}(e,k,c,z)$ checks the program and address
formats, the initial configuration, the length, each prescribed
nonhalting step including all unchanged registers, and a final
halt with output $z$.

This is a bounded predicate. For example the successive tails of
a list of code $a$ decrease strictly to zero. Their codes can be
stored as digits in base $a+2$ in a number below $(a+2)^{a+1}$.
Bounded division with remainder verifies the digits and each
head-tail equation. Repeat this at the fixed nesting depth of the
configuration format. Since components are strictly smaller than
the containing nonempty list code, $z<c$. Two successful records
agree step by step by induction up to the shorter length. No earlier
configuration is a halt, so their lengths and outputs agree.

Apply Theorem~\ref{growth:main} to the translation of
$\forall k\,\exists c,z\,\operatorname{Run}(\num e,k,c,z)$
with any parameters included in the program or supplied as numerals.
The existence argument gives totality, and at $x=k$ the witness
$c$ itself satisfies the strict upper bound. Auxiliary calculations
for the steps of other deterministic machines may be included in
the configuration records.
\end{proof}

\subsection{Consequences and limits of the comparison}

In the standard natural numbers the conclusion on domination assumes
$\NN\models\LT$, equivalently the corresponding reflection principle.
Constant programs rule out a common threshold independent of the
program and proof. Moreover $U_1$ proves $\LT$ by \eqref{huge:bounds}
and \eqref{upper:uniform}. It therefore proves total the program
searching successive tables for the first qualifying level. This
program computes $q$ itself, so even an eventual strict bound by
$q(k)$ fails for that theory.

Put $A=\PA+\LT$ and $U=\ZF+\forall m\in\omega\,E(m)$.
For a listed $S$, $A$ proves $\Con(S)$ by \eqref{comparison:rfn}.
This sentence can be written as a $\Pi^0_1$ assertion excluding
a successful contradiction-proof check, including its computation
record. Hence in $A$ it is one of the true premises available in
$S+\Gamma$. By consistency of the latter we have
$\Con(S+\Con(S))$, and by the $\omega$ interpretation we obtain
$\Con(\PA+\Con(S))$. Thus if $\PA+\Con(S)$ is consistent it cannot
prove $\LT$, by the second incompleteness theorem. Consistency of
$A$ suffices for this hypothesis. Likewise a consistent $S$ cannot
prove $\LT$, since that would make it prove $\Con(S)$.

For $V=U$ or $U_1$, a fixed proof of $\LT$ in $V$ and the arithmetic
interpretation give $\PA\vdash\Con(V)\to\Con(A)$. If $A$ is
consistent it therefore proves neither $\Con(V)$ nor uniform
arithmetic $\Sigma^0_1$ reflection for $V$. In the other direction
the latter reflection implies $\LT$ in $\PA$, by instantiating
the internal universal axiom to recover the corresponding scheme
and using \eqref{comparison:rfn}. Consequently, in the ordering
by provable implication over $\PA$, with the weaker sentence
written first, consistency of $A$ gives
\[
                \Con(S)<\LT<\RFN^{\rm arith}_{\Sigma^0_1}(V).
\]
Consistency is used here only to exclude the converse implications.

\phantomsection
\addcontentsline{toc}{section}{Formal verification and use of AI}
\section*{Formal verification and use of AI}

A Lean~4 formalization accompanying this paper is available at
\begin{center}
\url{https://github.com/Rogerhu12/laver-reflection}
\end{center}
It checks derivations in $\PA$ of the equivalences
\[
 \LT\ \longleftrightarrow\ \RFN^{\rm arith}_{\Sigma^0_1}(\TE)
 \qquad\text{and}\qquad
 \LT\ \longleftrightarrow\ \RFN^{\rm arith}_{\Sigma^0_1}(\THuge),
\]
of the statement that $\TE$, $\TE+\AC$ and $\THuge$ have the same
arithmetic consequences, and, in $\PA+\LT$, of the witness bounds
and the computation bound $g(k)<c<q(k)-1$ for programs that one of
these three theories proves total.

AI systems generated the mathematical draft and the Lean development,
and assisted with exposition and review.

\clearpage
\phantomsection

\end{document}